\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{tikz}
\usepackage{float}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{mathrsfs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[
    colorlinks=true,
    linkcolor=purple,
    citecolor=cyan,
    urlcolor=magenta
]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{maintheorem}{Main Theorem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\eps}{\varepsilon}
\numberwithin{equation}{section}

\title[Quasinilpotent operators without nontrivial relative invariant subspaces]{Quasinilpotent operators without nontrivial relative invariant subspaces in hyperfinite factors}

\author{Soumyashant Nayak}
\address{Statistics and Mathematics Unit, Indian Statistical Institute, 8th Mile, Mysore Road, RVCE Post, Bengaluru, Karnataka 560059, India}
\email{soumyashant@isibang.ac.in}

\subjclass[2020]{Primary 46L10, 47A15; Secondary 37A40, 46L36, 47B37}
\keywords{Relative invariant subspaces, invariant projections, quasinilpotent operators, weighted shifts, hyperfinite factors, type II, type III, crossed products, nonsingular dynamics, odometers}
\date{December 12, 2026}

\begin{document}
\raggedbottom

\begin{abstract}
We construct quasinilpotent weighted shifts without nontrivial relative
invariant subspaces in every hyperfinite factor of type $\mathrm{II}$ or
$\mathrm{III}$ with separable predual.  Our starting point is the
infinite-torus weighted-rotation construction of OpenAI in the hyperfinite
$\mathrm{II}_1$ factor.  We show that its obstruction to invariant
projections survives after adjoining a suitable nonsingular dynamical
system.  The resulting operator is again a weighted shift in a
group--measure--space crossed product.

The auxiliary dynamical system is a binary odometer into which large uniform
digits are inserted.  These digits make selected powers of the odometer
nearly trivial on the original binary coordinates, leave the Radon--Nikodym
cocycle unchanged, and confine the possible Maharam eigenvalues to a
Haar-null set.  The last two properties let us choose the torus angles so
that the product action is ergodic and has the same associated flow as the
binary model, which gives the required factor type.  In this way the
weighted-shift construction is transported from the hyperfinite
$\mathrm{II}_1$ factor to all hyperfinite factors of types
$\mathrm{II}_\infty$ and $\mathrm{III}$, and each resulting operator
generates an irreducible copy of the hyperfinite $\mathrm{II}_1$ factor
inside the ambient factor.  Independently, Chan has obtained quasinilpotent
generators without nontrivial invariant projections in these factors by a
CAR-algebra and direct-integral construction.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\mathcal H$ be a Hilbert space, let $\mathscr M\subseteq B(\mathcal H)$
be a von Neumann algebra, and let $T\in\mathscr M$.  We call a closed
$T$-invariant subspace $\mathcal K\subseteq\mathcal H$ a \emph{relative
invariant subspace} if its orthogonal projection belongs to $\mathscr M$.
For a given $T$, the relative invariant-subspace problem asks whether such a
subspace exists other than $\{0\}$ and $\mathcal H$.  Equivalently, it asks
whether there is a projection $E\in\mathscr M$, different from $0$ and $I$,
such that
\[
        (I-E)TE=0.
\]
We call such an $E$ a \emph{$T$-invariant projection}.  We consider only
factors, that is, von Neumann algebras whose center is $\C I$.

A type I factor is $B(\mathcal H)$ for some Hilbert space $\mathcal H$.  When
the predual is separable, the finite-dimensional cases are the matrix
factors $M_n(\C)$ and the infinite-dimensional case is $B(\ell^2)$.  For $n\ge2$, every operator in $M_n(\C)$ has an eigenvector and hence a
nontrivial invariant subspace, so the relative invariant-subspace problem has
a positive answer.  The one-dimensional factor $M_1(\C)=\C$ is the trivial
exception.
For $B(\ell^2)$ it is
the classical invariant-subspace problem.  A recent preprint by Claude (Anthropic) gives a bounded operator on
$\ell^2$ with no nontrivial closed invariant subspace \cite{ClaudeISP}.  That paper does not assert
quasinilpotence.  Such an operator can, however, be chosen quasinilpotent.
Badea \cite{BadeaISP} showed this by adding one smallness condition to the
coupled-block construction, and the author \cite{NayakISP} gave a
self-contained construction of a quasinilpotent example.

We begin with the weighted-shift construction in the hyperfinite
$\mathrm{II}_1$ factor.  The Haagerup--Schultz theorem produces invariant
projections for an operator whose Brown measure is not concentrated at one
point \cite{HS}.  A quasinilpotent operator has Brown measure concentrated at
$0$, so that theorem says nothing about its invariant projections.  Weighted
shifts in the hyperfinite $\mathrm{II}_1$ factor were studied by Zhu, Fang
and Shi \cite{ZFS}.  A preprint released by OpenAI \cite{OAIInv} constructs a nonzero
quasinilpotent weighted shift in the
hyperfinite $\mathrm{II}_1$ factor whose only invariant projections are $0$
and $I$.

The main theorem of \cite{OAIInv} concerns a prescribed irrational rotation
of a single circle, while Appendix~A gives a separate construction on the
infinite torus $\T^{\N}$: an ergodic product rotation $\sigma$ and an
explicit weight $w$ for which the corresponding weighted shift, viewed in
$L^\infty(\T^{\N})\rtimes_\sigma\Z$, has no nontrivial relative invariant
subspace.  This crossed product is the hyperfinite $\mathrm{II}_1$ factor,
and the torus model supplies the quantitative input used here.  The required
statements are collected in Theorem~\ref{thm:II1-estimates}.

We show that this construction survives after adjoining a suitable
nonsingular dynamical system.  This gives quasinilpotent weighted shifts
without nontrivial relative invariant subspaces in every hyperfinite factor
of type $\mathrm{II}_\infty$ or $\mathrm{III}$, again in
group--measure--space crossed products.  To pass from $\mathrm{II}_1$ to
types $\mathrm{II}_\infty$ and $\mathrm{III}$ we keep the rotation $\sigma$ and the
weight $w$ of the $\mathrm{II}_1$ construction, and for the given factor
$\mathscr M$ choose a nonsingular transformation $\rho$ of a probability
space $(Z,\nu)$ such that the crossed product by $\sigma\times\rho$ on
$\T^{\N}\times Z$ is isomorphic to $\mathscr M$.  The weight is unchanged,
now regarded as a function on $\T^{\N}\times Z$ independent of $z$.  In the
regular representation there is a canonical amplification
\[
   \Phi:L^\infty(\T^{\N})\rtimes_\sigma\Z
      \longrightarrow L^\infty(\T^{\N}\times Z)
                    \rtimes_{\sigma\times\rho}\Z,
   \qquad \widehat T=\Phi(T),
\]
and, after the Hilbert-space factors are reordered, $\widehat T$ is
$1_{L^2(Z)}\otimes T$; see Section~\ref{sec:stability}.  The operator itself
is therefore unchanged.  What changes is the ambient crossed product, and the
task is to control which invariant projections it contains.  We choose
$\rho$ so that the product action is ergodic and its selected powers
approach the identity in the sense required by the proof.  A binary odometer
with suitably inserted digits has both properties and realizes the required
factor type.

Write $\T=\R/\Z$.  By a \emph{product rotation} on $\T^{\N}$ we mean
$x\mapsto x+\theta$ for some $\theta\in\T^{\N}$.  If $\tau$ is an invertible
nonsingular transformation, $\mathsf S_\tau$ denotes the bilateral shift in
the regular crossed-product representation, and
$\mathsf S_\tau M_w$ is the weighted shift with weight $w$.  The remaining
standard conventions are recalled in Section~\ref{sec:prelim}.

\begin{maintheorem}
Let $\mathscr M$ be a hyperfinite factor of type $\mathrm{II}$ or $\mathrm{III}$ with separable
predual.  There exist a product rotation
\[
        \sigma:\T^{\N}\longrightarrow\T^{\N},\qquad
        \sigma(x)=x+\theta,
\]
a measurable weight $w:\T^{\N}\to[0,1]$ that is positive almost everywhere,
a standard probability space $(Z,\nu)$, and an invertible nonsingular
transformation $\rho:Z\to Z$ such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item the product transformation
\[
    \sigma\times\rho:\T^{\N}\times Z\longrightarrow\T^{\N}\times Z
\]
is free and ergodic;
\item $\mathscr M \cong L^\infty(\T^{\N}\times Z)\rtimes_{\sigma\times\rho}\Z$;

\item the weighted shift over $\sigma\times\rho$ with weight
\[
    (w\otimes1)(x,z)=w(x)
\]
is nonzero and quasinilpotent, and it has no nontrivial relative invariant
subspace: its only invariant projections in
$L^\infty(\T^{\N}\times Z)\rtimes_{\sigma\times\rho}\Z$ are $0$ and $I$;
\item the von Neumann algebra generated by this weighted shift is an
irreducible copy of the hyperfinite $\mathrm{II}_1$ factor $R$: if $\widehat T$
denotes the weighted shift in \textup{(iii)}, then
\[
   W^*(\widehat T)\cong R,
   \qquad
   W^*(\widehat T)'\cap
   \bigl(L^\infty(\T^{\N}\times Z)
          \rtimes_{\sigma\times\rho}\Z\bigr)=\C I.
\]
\end{enumerate}
For the hyperfinite $\mathrm{II}_1$ factor one may take $Z$ to be a one-point
space, and then $W^*(\widehat T)$ is the whole ambient factor.
\end{maintheorem}

In ambient types $\mathrm{II}_\infty$ and $\mathrm{III}$ the operator
$\widehat T$ does not generate the ambient factor, but by \textup{(iv)} it
generates an irreducible copy of the hyperfinite $\mathrm{II}_1$ factor
inside it; see Proposition~\ref{prop:base-generates} and
Remark~\ref{rem:generated-subfactor}.  Chan \cite{ChanHyperfinite} has
obtained, by a different route, quasinilpotent operators without nontrivial
relative invariant subspaces in the hyperfinite factors of types
$\mathrm{II}_\infty$ and $\mathrm{III}$.  He constructs a quasinilpotent
contraction $a$ generating the CAR algebra and, for every such factor
$\mathscr M$ with separable predual, an embedding under which the image $T$
satisfies
\[
       W^*(T)=\mathscr M,
       \qquad
       \operatorname{Lat}_{\mathscr M}(T)=\{0,I\}.
\]
His proof uses the coupled-block construction through a family of signed
product-vector representations and their direct integrals.  The two works
were carried out independently, and the author learned of
\cite{ChanHyperfinite} only when it appeared, shortly before the present
paper.

We assume familiarity with group--measure--space crossed products in their
regular representation and with nonsingular ergodic theory at the level of
Radon--Nikodym cocycles and the Maharam extension, both of which are
recalled in Section~\ref{sec:prelim}.  The proof uses two external inputs: the
quantitative $\mathrm{II}_1$ construction of \cite{OAIInv}, stated as
Theorem~\ref{thm:II1-estimates}, and the realization and classification of
ergodic hyperfinite measured relations collected in
Theorem~\ref{thm:relation-input}.  The other invariant-subspace preprints
cited above provide context but are not used in the proof.

The proof separates the operator-theoretic obstruction to invariant
projections from the ergodic-theoretic construction of an auxiliary
dynamical system that leaves this obstruction intact.  It begins in
Section~\ref{sec:background}, where a nontrivial
invariant projection is shown to force a definite lower bound on a scalar
convolution tail.  Section~\ref{sec:II1-input} extracts from the
$\mathrm{II}_1$ construction the opposite upper bound and identifies the
algebra generated by the base weighted shift.  Section~\ref{sec:stability}
shows that the contradiction survives after adjoining a nonsingular auxiliary
dynamical system whose selected graph measures approach the diagonal and
whose product with the torus rotation is ergodic.  Such a dynamical system is
constructed in Section~\ref{sec:crossed-product-realizations} by inserting
large uniform digits into a binary odometer.  The no-carry property gives
diagonal approximation, while the same digits preserve the Radon--Nikodym
cocycle and constrain the Maharam eigenvalues enough to make the product
ergodic without changing the associated flow.  The two parameter refinements
of the torus construction and the verification of the imported estimates are
given in Appendix~\ref{app:II1-details}.

\section{Preliminaries}\label{sec:prelim}

We collect the conventions used throughout the paper: measure-theoretic
notation, nonsingular transformations, the Maharam extension and associated
flow, and the group--measure--space crossed product in its regular
representation.  For crossed products we use Takesaki
\cite[Chapter~X]{Tak2}; for ergodic transformation groups and type criteria,
see \cite[Chapter~XIII]{Tak3} and Kadison--Ringrose
\cite[\S8.6 and Chapter~13]{KR2}.  The orbit-equivalence results needed to
identify the factor are stated later, where they enter the proof, in
Section~\ref{sec:crossed-product-realizations}.

Throughout, $\mathcal H$ denotes a Hilbert space (with decorations when
needed), $\mathscr M$ a von Neumann algebra, and $I$ the identity operator.
Projections are denoted by capital Roman letters, principally $E$, and the
scalar entries of the matrix of $E$ in the regular representation by
$e_{ij}$.  The symbol $\chi_A$ is the characteristic function of a
measurable set $A$, and $\mathcal E$ is reserved for operator-algebraic
conditional expectations.

\subsection{Measure and dynamical conventions}

A \emph{standard Borel space} is a measurable space isomorphic to a Borel
subset of a complete separable metric space.  A \emph{standard probability
space} is the completion of a Borel probability measure on a standard Borel
space.  A \emph{standard $\sigma$-finite measure space} is defined
analogously using a $\sigma$-finite Borel measure.

We use standard measure-theoretic notation.  If the map $S:X\to Y$ is measurable and $\mu$ is a measure on $X$, we denote the push-forward
measure on $Y$ by $S_*\mu$.  We write $\nu\ll\mu$
for absolute continuity, and $\beta_j\Rightarrow\beta$ for weak convergence
against continuous functions on compact metrizable spaces.  For a finite measure $\beta$ on $X\times X$, its first and second
marginals are the measures $\beta^{(1)}$ and $\beta^{(2)}$ on $X$ defined by
\[
   \beta^{(1)}(A)=\beta(A\times X),\qquad
   \beta^{(2)}(A)=\beta(X\times A)
\]
for measurable sets $A\subseteq X$.  If $\mu$ is a probability measure on $X$, define the diagonal map
\[
      d_X:X\longrightarrow X\times X,\qquad d_X(x)=(x,x).
\]
The diagonal measure is
\[
      \Delta_X=(d_X)_*\mu.
\]
\begin{definition}
\label{def:dynamical-conventions}
Let $(Y,\mu)$ be a standard $\sigma$-finite measure space and let
$\tau:Y\to Y$ be an invertible measurable transformation.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We say that $\tau$ is \emph{nonsingular} if the measures
$\mu\circ\tau^{-1}$ and $\mu$ are equivalent.  We use the convention
\[
   (\mu\circ\tau^n)(A)=\mu(\tau^n A)
\]
for every measurable set $A$, and write
\[
    (\tau^n)'=\frac{d(\mu\circ\tau^n)}{d\mu}
\]
for the Radon--Nikodym derivative of the $n$th iterate.
\item We say that $\tau$ is \emph{measure preserving} if
$\mu(\tau^{-1}A)=\mu(A)$ for every measurable set $A$.
\item A measurable set $W$ is said to be \emph{wandering} if the sets
$\tau^nW$, $n\in\Z$, are pairwise disjoint modulo null sets.  We say that
$\tau$ is \emph{conservative} if it has no wandering set of positive measure,
or equivalently, if every measurable set of positive measure returns to
itself under some nonzero iterate on a set of positive measure.
\item We say that $\tau$ is \emph{ergodic} if every measurable set $A$ with
$\tau^{-1}A=A$ modulo null sets is null or conull.
\item We say that $\tau$ is \emph{free} if $\mu\{y:\tau^ny=y\}=0$ for every
$n\ne0$.
\end{enumerate}
\end{definition}

A countable measured equivalence relation $\mathcal R$ on $(Y,\mu)$ is said
to be \emph{ergodic} if every measurable $\mathcal R$-saturated set is null
or conull.  We also fix the convention for the Maharam extension, which is
used in Sections~\ref{sec:stability} and~\ref{sec:crossed-product-realizations}.  If $\tau$ is
invertible and nonsingular, its \emph{Maharam extension} is the measurable transformation
\begin{equation}\label{eq:maharam-extension-early}
   \tau^{\mathrm M}:Y\times\R\longrightarrow Y\times\R,\qquad
   \tau^{\mathrm M}(y,t)
      =\bigl(\tau y,t-\log\tau'(y)\bigr),
      \qquad (y,t)\in Y\times\R.
\end{equation}
With the convention above, a direct change of variables shows that
$\tau^{\mathrm M}$ preserves the measure $d\mu(y)e^t\,dt$ on
$Y\times\R$.  This is Maharam's extension \cite{Mah64}.  A measurable
function $g:Y\times\R\to\C$ will be called
\emph{Maharam invariant} if $g\circ\tau^{\mathrm M}=g$ almost everywhere.
Thus $L^\infty(Y\times\R)^{\tau^{\mathrm M}}$ is the algebra of
essentially bounded Maharam-invariant functions.  For each real number
$s\in\R$, define the translation
\[
   \operatorname{tr}_s:Y\times\R\longrightarrow Y\times\R,\qquad
   \operatorname{tr}_s(y,t)=(y,t+s).
\]
The transformations $\operatorname{tr}_s$ commute with $\tau^{\mathrm M}$ and
therefore act on $L^\infty(Y\times\R)^{\tau^{\mathrm M}}$.  Define
\[
   \Theta:\R\longrightarrow
      \operatorname{Aut}\bigl(L^\infty(Y\times\R)^{\tau^{\mathrm M}}\bigr),
   \qquad
   \Theta_s(g)=g\circ\operatorname{tr}_s.
\]
The action $\Theta$ is called the \emph{associated flow} of $\tau$.  It is
the dynamical form of the invariant used in Krieger's classification of
ergodic nonsingular transformations up to orbit equivalence and in the
Connes--Takesaki theory of the flow of weights \cite{Kri76,CT77}.  For a
type $\mathrm{III}$ factor of the form $L^\infty(Y)\rtimes_\tau\Z$, it is the flow
of weights.  In Section~\ref{sec:crossed-product-realizations} this is the
invariant that must be preserved when the transformation is modified.  We
shall also use measurable functions $c:Y\times\R\to\C$ satisfying
equations of the form
\[
       c\circ\tau^{\mathrm M}=\zeta c,
       \qquad \zeta\in\T.
\]
The displayed equation is the eigenvalue equation for the Maharam extension,
with eigenvalue $\zeta$.  The special value $\zeta=1$ gives Maharam
invariance.

\subsection{Crossed products}

We use the standard terminology for factors and their types: a factor
without minimal projections is of type $\mathrm{II}_1$ if it has a faithful
normal tracial state, of type $\mathrm{II}_\infty$ if it has a faithful
normal semifinite trace that is not finite, and of type $\mathrm{III}$ if it has no
faithful normal semifinite trace at all.  Apart from the Feldman--Moore
algebra of a measured relation, which appears in
Section~\ref{sec:crossed-product-realizations}, the crossed product below is
the only construction of von Neumann algebras we use.

\begin{definition}\label{def:gms-crossed-product}
Let $(Y,\mu)$ be a standard $\sigma$-finite measure space and let
$\tau:Y\to Y$ be an invertible nonsingular transformation.  Define the
automorphism
\[
   \alpha:L^\infty(Y,\mu)\longrightarrow L^\infty(Y,\mu),\qquad
   \alpha(g)=g\circ\tau^{-1}.
\]
Set
\[
   \mathcal K=L^2(Y,\mu)\otimes\ell^2(\Z).
\]
We regard a vector $\xi\in\mathcal K$ as a sequence $(\xi_j)_{j\in\Z}$
of elements of $L^2(Y,\mu)$.  The regular covariant representation consists
of the representation
\[
   \pi:L^\infty(Y,\mu)\longrightarrow B(\mathcal K),
   \qquad
   (\pi(a)\xi)_j=(a\circ\tau^j)\xi_j,
\]
and the bilateral shift
\[
   \mathsf S_\tau:\mathcal K\longrightarrow\mathcal K,
   \qquad (\mathsf S_\tau\xi)_j=\xi_{j-1}.
\]
The operator $\mathsf S_\tau$ is unitary and satisfies the covariance
relation
\[
   \mathsf S_\tau\pi(a)\mathsf S_\tau^*=\pi(\alpha(a)).
\]
The \emph{group--measure--space crossed product}
\[
   \mathscr M=L^\infty(Y,\mu)\rtimes_\tau\Z
\]
is the von Neumann algebra generated by $\pi(L^\infty(Y,\mu))$ and
$\mathsf S_\tau$ in this representation.  We suppress $\pi$ from the notation
except when it helps distinguish a function from its multiplication operator.
The canonical faithful normal conditional expectation
$\mathcal E:\mathscr M\to L^\infty(Y,\mu)$ is characterized on finite Fourier
sums by
\[
   \mathcal E\!\left(\sum_{n\in\Z}a_n\mathsf S_\tau^n\right)=a_0.
\]
\end{definition}

\subsection{Regular representation formulas for weighted shifts}\label{sec:regular-formulas}

Throughout this subsection, $(Y,\mu)$ is a standard $\sigma$-finite measure
space, $\tau:Y\to Y$ is an invertible nonsingular transformation, and
$\mathscr M=L^\infty(Y,\mu)\rtimes_\tau\Z$ is its crossed product in the
regular representation on $\mathcal K=L^2(Y,\mu)\otimes\ell^2(\Z)$
(Definition~\ref{def:gms-crossed-product}).  From
Definition~\ref{def:weighted-shift} on, $w:Y\to[0,1]$ is a fixed weight and
$T=\mathsf S_\tau M_w$ the corresponding weighted shift.

\begin{definition}\label{def:crossed-product-matrix}
Use the regular representation of Definition~\ref{def:gms-crossed-product} on
\[
   \mathcal K=L^2(Y,\mu)\otimes\ell^2(\Z)
      \cong\bigoplus_{j\in\Z}L^2(Y,\mu).
\]
Relative to this direct-sum decomposition, every operator
$X\in\mathscr M\subseteq B(\mathcal K)$ has a bi-infinite operator matrix
$[X_{ij}]_{i,j\in\Z}$, where each matrix entry is an operator
\[
   X_{ij}:L^2(Y,\mu)\longrightarrow L^2(Y,\mu).
\]
We call $[X_{ij}]$ the \emph{matrix of $X$ in the regular representation}.
By Lemma~\ref{lem:matrix-entries} below, for an operator in the crossed
product each entry $X_{ij}$ is multiplication by a function in
$L^\infty(Y,\mu)$, and we identify the multiplication operator with its
defining function.  Equivalently, identify
\[
   \mathcal K\cong L^2\bigl(Y;\ell^2(\Z)\bigr).
\]
Every operator $X$ in the crossed product is decomposable in this
identification: after choosing measurable representatives there is a
measurable field $y\mapsto X_y\in B(\ell^2(\Z))$ such that
$(X\xi)(y)=X_y\xi(y)$ almost everywhere.  Products and adjoints are then
computed fiberwise almost everywhere.  Consequently, if the operator
$E\in\mathscr M$ is a projection and its scalar matrix entries are denoted
by $e_{ij}$, then
\[
   E_y=[e_{ij}(y)]_{i,j\in\Z}
\]
is a projection on $\ell^2(\Z)$ for almost every $y$.  This is the fiberwise
form of the regular crossed-product representation.  See Takesaki
\cite[Chapter~X, \S1]{Tak2}.
\end{definition}

\begin{lemma}\label{lem:matrix-entries}
For every $X\in\mathscr M$, each entry $X_{ij}$ is multiplication by a
function in $L^\infty(Y,\mu)$, namely
\begin{equation}\label{eq:regular-matrix}
   X_{ij}=\alpha^{-j}\!\left(\mathcal E(\mathsf S_\tau^{\,j-i}X)\right),\qquad i,j\in\Z,
\end{equation}
where $\mathcal E$ is the canonical conditional expectation.  In particular,
\[
   X_{i+1,j+1}=\alpha^{-1}(X_{ij}),\qquad
   a_{ij}=\delta_{ij}\alpha^{-j}(a),\qquad
   (\mathsf S_\tau)_{ij}=\delta_{i,j+1}I,
\]
so the multiplication algebra acts diagonally while $\mathsf S_\tau$ shifts
the summands.
\end{lemma}

\begin{proof}
For the generators, $\pi(a)$ is diagonal with entries
$\alpha^{-j}(a)$, while the bilateral shift has the identity on one
off-diagonal.  Hence every finite Fourier sum $\sum_na_n\mathsf S_\tau^n$ has
multiplication-operator entries, and \eqref{eq:regular-matrix} holds for it
by direct computation.  Finite Fourier sums are $\sigma$-weakly dense in the crossed product.
The coordinate map $X\mapsto X_{ij}$ is $\sigma$-weakly continuous on
bounded sets, while the conditional expectation is normal.  Passing to a
$\sigma$-weak limit therefore gives \eqref{eq:regular-matrix}.  Since the
multiplication algebra is $\sigma$-weakly closed, the remaining
conclusions follow as well.
\end{proof}

\begin{definition}\label{def:weighted-shift}
Let $w:Y\to[0,1]$ be measurable and positive almost everywhere, and let
$M_w=\pi(w)$ be the corresponding multiplication operator in the regular
representation of Definition~\ref{def:gms-crossed-product}.  The
\emph{weighted shift} associated with $(\tau,w)$ is
\[
   T=\mathsf S_\tau M_w\in\mathscr M.
\]
For almost every point $y\in Y$, the fiber of $T$ is the bilateral weighted
shift
\[
   T_y:\ell^2(\Z)\longrightarrow\ell^2(\Z),\qquad
   T_y e_k=w(\tau^k y)e_{k+1}.
\]
Consequently, if the projection $E\in\mathscr M$ is $T$-invariant, then
$(I-E_y)T_yE_y=0$ for almost every $y$, and hence
$\operatorname{ran}E_y$ is $T_y$-invariant almost everywhere.
For every positive integer $n$, define the orbit-product function
\[
   F_n:Y\longrightarrow(0,1],\qquad
   F_n(y)=\prod_{r=0}^{n-1}w(\tau^r y),
\]
and set $F_0(y)=1$.  Equivalently, as an element of $L^\infty(Y,\mu)$,
\begin{equation}\label{eq:positive-cocycle}
   F_n=\prod_{r=0}^{n-1}\alpha^{-r}(w).
\end{equation}
The orbit-product functions satisfy
\[
   F_{m+n}(y)=F_n(y)F_m(\tau^n y).
\]
Because of this identity, the family $(F_n)$ is called the (multiplicative)
\emph{cocycle} of $w$.  On the conull set where all orbit products are nonzero, define
$F_{-n}:Y\to(0,\infty)$ by
$F_{-n}(y)=F_n(\tau^{-n}y)^{-1}$ for $n>0$.
\end{definition}

\begin{lemma}\label{lem:cocycle-powers}
For the weighted shift $T=\mathsf S_\tau M_w$ and the cocycle $F_n$, we have
\begin{equation}\label{eq:weighted-shift-formula}
   T_{k+1,k}=\alpha^{-k}(w),\qquad
   (T^n)_{k+n,k}=\alpha^{-k}(F_n),\qquad
   \|T^n\|=\|F_n\|_\infty.
\end{equation}
\end{lemma}

\begin{proof}
A direct multiplication in the matrix form of the regular representation proves the
three identities.
\end{proof}

The identity $\|T^n\|=\|F_n\|_\infty$ reduces quasinilpotence to the size of
the orbit products $F_n$.  The other two formulas are used below to compare the
fibers $T_x$ and $T_y$ at different points.

\subsection{Torus rotations}

Let $\T=\R/\Z$.  For a vector $\theta=(\theta_i)_{i\ge1}\in\T^{\N}$,
consider the translation
\[
   \sigma:\T^{\N}\longrightarrow\T^{\N},\qquad
   \sigma(x)=x+\theta.
\]
The characters of $\T^{\N}$ are the functions
$x\mapsto e^{2\pi im\cdot x}$ with $m\in\Z^{(\N)}$ a finitely supported
integer vector, and $\sigma$ multiplies such a character by
$e^{2\pi im\cdot\theta}$.  Expanding an invariant function in characters
shows that $\sigma$ is ergodic for Haar measure exactly when
\[
     m\cdot\theta\notin\Z
     \qquad(0\ne m\in\Z^{(\N)}),
\]
and that in this case $\sigma$ is also free.  We refer to the displayed
condition by saying that $1,\theta_1,\theta_2,\ldots$ are rationally
independent.  The numbers $e^{2\pi im\cdot\theta}$ are the eigenvalues of
$\sigma$, and they reappear in Section~\ref{sec:crossed-product-realizations} as the values that
the auxiliary transformation must avoid.

\section{From an invariant projection to a large convolution tail}\label{sec:background}

The argument in this section does not use the torus construction and
applies to a weighted shift over an arbitrary nonsingular transformation.

To see the idea in its simplest form, take a single bilateral weighted
shift $T_0e_k=w_ke_{k+1}$ on $\ell^2(\Z)$ with $w_k>0$, and let $E_0$ be a
projection whose range is $T_0$-invariant.  Then $T_0^nE_0e_0$ lies in
$\operatorname{ran}E_0$, so
\[
   \langle T_0^nE_0e_0,(I-E_0)e_0\rangle=0\qquad(n\ge0).
\]
Written in the standard basis, this says that a certain convolution of the
zeroth column of $E_0$ with the zeroth row of $I-E_0$ vanishes.  On its
own this is no obstruction, since it merely restates invariance.  The crossed
product supplies a whole field of such shifts $T_x$, one for each point $x$, and for two points $x,y$ on one orbit
there is an explicit diagonal operator intertwining $T_x$ and $T_y$.  Pushing
the zeroth column of $E_x$ through this intertwiner into
$\operatorname{ran}E_y$ gives the same identity with two different fibers and
with the entries of the intertwiner as extra weights.  When those weights are
very small outside a finite window of indices, the identity becomes
impossible.

To make this quantitative, we use the transported zeroth column to obtain
an exact scalar convolution.  After truncation to
$[-K,K]$, the retained terms are the coefficients of a product of two
nonzero Laurent polynomials.  One of these coefficients is therefore bounded
away from zero on the relevant compact set.  Since the full convolution
vanishes, the omitted terms must cancel a quantity of definite size.  This
yields Theorem~\ref{thm:one-column-obstruction}.

\subsection{The zeroth column is visible}

Only the zeroth column of an invariant projection will be used.  The first
point is that this column cannot miss either the projection or its complement
on a set of positive measure.  Ergodicity enters the
operator-theoretic obstruction only here.

\begin{lemma}\label{lem:strictdiag}
Let $(Y,\mu)$ be a non-atomic standard probability space and let
$\tau:Y\to Y$ be invertible, nonsingular and ergodic.  Let
$T=\mathsf S_\tau M_w$ be the weighted shift of
Definition~\ref{def:weighted-shift}, and let $E\in\mathscr M$ be a nonzero
proper $T$-invariant projection with matrix $[e_{ij}]$ in the regular representation.  Then
\[
   0<e_{00}(y)<1
\]
for almost every $y$.
\end{lemma}

\begin{proof}
First note that $\tau$ is conservative.  Indeed, if a wandering set $W$ had
positive measure, non-atomicity would give a partition
$W=W_0\sqcup W_1$ into two sets of positive measure.  Their orbit
saturations would be disjoint invariant sets of positive measure, contrary
to ergodicity.

For almost every $y$, the range of $E_y$ is invariant under the operator
$T_y$ given by
\[
     T_ye_k=w(\tau^ky)e_{k+1},
\]
and by the covariance relation $X_{i+1,j+1}=\alpha^{-1}(X_{ij})$ of
Lemma~\ref{lem:matrix-entries}, we have
\[
     e_{kk}(y)=\|E_ye_k\|^2=e_{00}(\tau^ky).
\]
Since the weight $w$ is strictly positive almost everywhere,
\[
 e_{00}(y)>0\Longrightarrow e_{00}(\tau y)>0,
 \qquad
 e_{00}(y)=1\Longrightarrow e_{00}(\tau y)=1.
\]
Indeed, in the first case, the vector $E_ye_0$ is nonzero and the coefficient
of $e_1$ in $T_yE_ye_0$ is nonzero.  Since $T_yE_ye_0$ belongs to
$\operatorname{ran}E_y$, this implies $E_ye_1\ne0$, and hence
$e_{11}(y)>0$.  In the second case, $E_ye_0=e_0$, so
$w(y)e_1=T_ye_0$ belongs to $\operatorname{ran}E_y$, and therefore
$E_ye_1=e_1$ and $e_{11}(y)=1$.

Thus the sets $\{e_{00}>0\}$ and $\{e_{00}=1\}$ are forward invariant.
In an invertible conservative system, every forward-invariant measurable set
$A$ is invariant modulo null sets, because $A\setminus\tau A$ is wandering
and therefore null.  Ergodicity now makes
each of the two sets above null or conull.  The first cannot be null unless
$E=0$, and the second cannot be conull unless $E=I$.  We conclude that
$0<e_{00}<1$ almost everywhere.
\end{proof}

\subsection{Transporting one column and obtaining the convolution}

We compare the zeroth columns in two fibers on the same orbit.  The
comparison is exact there, and the orbit-graph approximation will later pass the
same identity to the testing pairs.

\begin{definition}\label{def:diagonal-intertwiner}
Let $x,y\in Y$ be points lying in the conull set on which all cocycle values
are defined, and assume that
\[
       \sup_{k\in\Z}\frac{F_k(y)}{F_k(x)}<\infty.
\]
The \emph{diagonal intertwiner from $x$ to $y$} is the bounded diagonal
operator
\[
   \mathcal D_{x,y}:\ell^2(\Z)\longrightarrow\ell^2(\Z),\qquad
   \mathcal D_{x,y}e_k=\frac{F_k(y)}{F_k(x)}e_k.
\]
Whenever the displayed operators are bounded, the cocycle identity gives
\[
   \mathcal D_{x,x}=I,
   \qquad
   \mathcal D_{y,z}\mathcal D_{x,y}=\mathcal D_{x,z},
   \qquad
   \mathcal D_{x,y}T_x=T_y\mathcal D_{x,y}.
\]
\end{definition}

Thus the cocycle ratios intertwine the two evaluated weighted shifts:
\[
\begin{CD}
\ell^2(\Z) @>{T_x}>> \ell^2(\Z)\\
@V{\mathcal D_{x,y}}VV @VV{\mathcal D_{x,y}}V\\
\ell^2(\Z) @>{T_y}>> \ell^2(\Z).
\end{CD}
\]
For invariant projections we use one consequence of the intertwining
relation: $\mathcal D_{x,y}$ maps the zeroth column $E_xe_0$ into
$\operatorname{ran}E_y$.  Lemma~\ref{lem:compact-transfer} and
Proposition~\ref{prop:lift-testing} pass this identity from orbit pairs to the limiting pair measures used in the tail
estimate.

\begin{definition}\label{def:column-identity}
Let the projection matrices $E_x$ and $E_y$ be obtained by evaluating a
projection $E\in\mathscr M$.  A pair of points $(x,y)\in Y\times Y$ for which
$\mathcal D_{x,y}$ is bounded is said to \emph{satisfy the column identity}
if
\begin{equation}\label{eq:column-identity}
     (I-E_y)\mathcal D_{x,y}E_xe_0=0.
\end{equation}
Equivalently, $\mathcal D_{x,y}E_xe_0\in\operatorname{ran}E_y$.  In
coordinates this reads
\begin{equation}\label{eq:comparison-coefficients}
 \sum_{k\in\Z}(\delta_{ak}-e_{ak}(y))
      \frac{F_k(y)}{F_k(x)}e_{k0}(x)=0,
      \qquad a\in\Z.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:orbit-pair}
Let $E\in\mathscr M$ be a $T$-invariant projection and fix an integer
$n\ge1$.  Then for almost every point $y\in Y$, writing $y'=\tau^ny$, we
have $\sup_kF_k(y')/F_k(y)<\infty$, and the pair of points $(y,y')$
satisfies the column identity.
\end{lemma}

\begin{proof}
Let $\mathsf R_n:\ell^2(\Z)\to\ell^2(\Z)$ be the bilateral translation
$\mathsf R_ne_k=e_{k+n}$.  The covariance relation of Lemma~\ref{lem:matrix-entries},
$e_{i+n,j+n}(y)=e_{ij}(\tau^ny)$, gives
\[
      E_{\tau^n y}=\mathsf R_n^{-1}E_y\mathsf R_n
\]
for almost every $y$.  By Lemma~\ref{lem:cocycle-powers}, the evaluated
weighted shift satisfies
\[
      T_y^n e_k=F_n(\tau^k y)e_{k+n}.
\]
Since $(I-E)T^nE=0$, the vector $T_y^nE_ye_0$ belongs to
$\operatorname{ran}E_y$.  Applying $\mathsf R_n^{-1}$ and using the covariance of
$E_y$ shows that
\[
      \mathsf R_n^{-1}T_y^nE_ye_0\in\operatorname{ran}E_{\tau^n y}.
\]
For $y'=\tau^ny$, the cocycle identity gives, for every $k\in\Z$,
\[
   \frac{F_k(y')}{F_k(y)}
      =\frac{F_n(\tau^k y)}{F_n(y)}.
\]
Consequently,
\[
      \mathcal D_{y,y'}E_ye_0
        =F_n(y)^{-1}\mathsf R_n^{-1}T_y^nE_ye_0
        \in\operatorname{ran}E_{y'},
\]
which is the column identity.  Finally, because $0<F_n\le1$,
\[
   \frac{F_k(y')}{F_k(y)}
      =\frac{F_n(\tau^ky)}{F_n(y)}
      \le \frac1{F_n(y)},
\]
so the diagonal operator $\mathcal D_{y,y'}$ is bounded.
\end{proof}

For a pair $(x,y)$ satisfying the column identity, apply powers of $T_y$ to
$\mathcal D_{x,y}E_xe_0$ and pair with $(I-E_y)e_0$.  This gives the scalar
convolution.

\begin{lemma}\label{lem:exact-convolution}
Let $E\in\mathscr M$ be a $T$-invariant projection, and let the pair of
points $(x,y)\in Y\times Y$ satisfy the column identity for $E$.  Define
\[
   A_r=\frac{e_{r0}(x)}{F_r(x)},\qquad
   B_r=F_{-r}(y)\bigl(\delta_{r0}-\overline{e_{-r,0}(y)}\bigr).
\]
Then for every $n\ge0$, we have
\begin{equation}\label{eq:exact-convolution}
   \sum_{r\in\Z}A_rB_{-n-r}
   =\sum_{r\in\Z}\frac{F_{n+r}(y)}{F_r(x)}
        e_{r0}(x)\bigl(\delta_{n+r,0}-\overline{e_{n+r,0}(y)}\bigr)=0.
\end{equation}
The series is absolutely convergent, and
\[
   A_0=e_{00}(x),\qquad B_0=1-e_{00}(y).
\]
\end{lemma}

\begin{proof}
Let $u=\mathcal D_{x,y}E_xe_0\in\ell^2(\Z)$ be the transported zeroth-column vector.  By the column identity, we have
$u\in\operatorname{ran}E_y$.  Since this range is $T_y$-invariant, we have
$T_y^nu\in\operatorname{ran}E_y$ for every $n\ge0$, so
\[
   \langle T_y^nu,(I-E_y)e_0\rangle=0.
\]
Expanding this scalar identity in the standard basis gives
\eqref{eq:exact-convolution}, because the coefficient of $e_{n+r}$ in $T_y^nu$ is
$F_n(\tau^ry)\,F_r(y)F_r(x)^{-1}e_{r0}(x)=F_{n+r}(y)F_r(x)^{-1}e_{r0}(x)$,
and the coefficient of $e_{n+r}$ in $(I-E_y)e_0$ is
$\delta_{n+r,0}-e_{n+r,0}(y)$.  For a fixed $n\ge0$, note that
\[
 \frac{F_{n+r}(y)}{F_r(x)}
   =F_n(\tau^ry)\frac{F_r(y)}{F_r(x)}
   \le \|\mathcal D_{x,y}\|,
\]
since $0<F_n\le1$.  Moreover, the two coefficient sequences
$(e_{r0}(x))_r$ and $(\delta_{n+r,0}-\overline{e_{n+r,0}(y)})_r$ have
$\ell^2$-norm at most one.  The absolute convergence of the series follows
from the Cauchy--Schwarz inequality.
\end{proof}

The operator-algebraic argument is therefore reduced to the exact scalar
convolution.  The remaining input is finite-dimensional: if the coefficients
with indices in $[-K,K]$ are retained and the others discarded, the retained
part of the convolution cannot be small in every coefficient.  Hence the
discarded terms must cancel a retained coefficient of modulus at least the
number $\eps(K,D,a)$ defined below.

\subsection{Finite-window obstruction}

A product of two nonzero Laurent polynomials cannot vanish because
$\C[z,z^{-1}]$ is an integral domain.  If all coefficients with indices in
$[-K,K]$ are bounded by one number $D$ and both constant coefficients have
modulus at least $a>0$, the possible pairs of coefficient vectors form a
compact set.  The next lemma therefore gives one number
$\eps(K,D,a)>0$ that bounds from below at least one product coefficient of
degree $0,-1,\ldots,-2K$.
This agrees with the finite-convolution constant in
\cite[Lemma~2.2]{OAIInv}.  We reproduce the short compactness argument and
use this normalization of $\eps(K,D,a)$ throughout.

\begin{lemma}\label{lem:finite-convolution}
Let $K\ge0$ be an integer and let $D\ge a>0$.  Then there is
$\eps(K,D,a)>0$ such that for all Laurent polynomials
\[
   A^{(K)}(z)=\sum_{|r|\le K}A_rz^r,
   \qquad
   B^{(K)}(z)=\sum_{|r|\le K}B_rz^r,
\]
with $|A_r|,|B_r|\le D$ and $|A_0|,|B_0|\ge a$, we have
\begin{equation}\label{eq:finite-laurent-lower-bound}
   \max_{0\le n\le2K}|(A^{(K)}B^{(K)})_{-n}|
   \ge\eps(K,D,a).
\end{equation}
\end{lemma}

\begin{proof}
Since $\C[z,z^{-1}]$ has no zero divisors, we have $A^{(K)}B^{(K)}\ne0$.
More concretely, the least exponent occurring in each factor lies between
$-K$ and $0$, so that the least exponent in the product lies between $-2K$
and $0$, and has a nonzero coefficient.  Thus the maximum in
\eqref{eq:finite-laurent-lower-bound} is positive.  Consider the set
\[
 \mathfrak K(K,D,a)=\left\{
   ((A_r)_{|r|\le K},(B_r)_{|r|\le K}):
   |A_r|,|B_r|\le D,\ |A_0|,|B_0|\ge a
 \right\}.
\]
This set is a compact subset of
$\C^{2K+1}\times\C^{2K+1}$.  The function
\[
 ((A_r),(B_r))\longmapsto
 \max_{0\le n\le2K}
 \left|\sum_{\substack{|r|\le K\\|n+r|\le K}}
 A_rB_{-n-r}\right|
\]
is continuous and strictly positive on $\mathfrak K(K,D,a)$.  We define
$\eps(K,D,a)$ to be its minimum.  Compactness gives
$\eps(K,D,a)>0$.
\end{proof}

Returning to the exact convolution, suppose that the retained coefficients
of $A$ and $B$ satisfy the bounds in Lemma~\ref{lem:finite-convolution}.
Then at least one retained convolution coefficient has modulus at least
$\eps(K,D,a)$.  Since the corresponding full convolution coefficient is
zero, the omitted terms must cancel it.  Integrating this pointwise statement
gives the lower bound below.
\begin{theorem}[Lower bound for the convolution tail]\label{thm:one-column-obstruction}
Let $E\in\mathscr M$ be a $T$-invariant projection, and for a pair
$(x,y)\in Y\times Y$ satisfying the column identity let
$A_r=A_r(x,y)$ and $B_r=B_r(x,y)$ be the coefficient sequences of
Lemma~\ref{lem:exact-convolution}.  Let $\eps(K,D,a)>0$ be the constant
of Lemma~\ref{lem:finite-convolution}.  Let $\beta$ be a finite measure on
$Y\times Y$, and let $\Omega\subseteq Y\times Y$ be a measurable set with
$\beta(\Omega)\ge c>0$ on which the column identity, and hence the exact
convolution identity, holds.
Suppose that on $\Omega$, we have
\[
   |A_r|,|B_r|\le D\quad(|r|\le K),
   \qquad |A_0|,|B_0|\ge a.
\]
For $0\le n\le2K$, let
\[
   \mathcal O_{K,n}=\{r\in\Z:\ |r|>K\text{ or }|n+r|>K\},\qquad
   \mathcal T_n=\sum_{r\in\mathcal O_{K,n}}A_rB_{-n-r}.
\]
Then we have
\begin{equation}\label{eq:integrated-tail-lower-bound}
   c\,\eps(K,D,a)
   \le \sum_{n=0}^{2K}\int_\Omega|\mathcal T_n|\,d\beta.
\end{equation}
\end{theorem}

\begin{proof}
Since the full convolution vanishes, we have
$(A^{(K)}B^{(K)})_{-n}=-\mathcal T_n$ for $0\le n\le2K$.  The assertion
follows by applying Lemma~\ref{lem:finite-convolution} pointwise on $\Omega$, and
then summing over $n$ and integrating over $\Omega$.
\end{proof}

Theorem~\ref{thm:one-column-obstruction} is the lower bound.  The upper
bound, which contradicts it, is provided by the torus construction.  It is
stated as property \textup{(T)} of Theorem~\ref{thm:II1-estimates} and
applied in the proof of Theorem~\ref{thm:stability}.

\section{\texorpdfstring{The quantitative $\mathrm{II}_1$ input}{The quantitative type II1 input}}\label{sec:II1-input}

Theorem~\ref{thm:one-column-obstruction} gives a lower bound on the
convolution tail forced by a nontrivial invariant projection.  The torus
construction of \cite{OAIInv} supplies the opposite estimate.  It provides a
rotation $\sigma$, a weight $w$, and measures on pairs of points for which
the column identity holds while the cocycle ratios are small outside a
finite window.  Theorem~\ref{thm:II1-estimates} records the part of that
construction needed below.  The rest of the section identifies the algebra
generated by the base weighted shift and states the weak-limit lemma needed
after adjoining the auxiliary dynamical system.

Two parameter refinements are needed.  At stage $j$ the integer recursion
chooses a finite set $\cA_j$ of selected times, and we require these times to be
multiples of an integer $H_j$ already determined by the earlier stages.  We
also take the block parameter large enough that the stage-$j$ bad sets in
angle space have a prescribed summable total measure.  The entire integer
recursion, including all $H_j$ and $\cA_j$, is fixed before the angle vector
is chosen.  Appendix~\ref{app:II1-details} verifies that both refinements are
compatible with the source recursion, whose stage parameter is subject only
to lower bounds, and carries out the angle selection by finite-dimensional
measure estimates at each stage.

Throughout this section and Appendix~\ref{app:II1-details}, $X=\T^{\N}$ carries Haar
probability measure $\mu$, and $\sigma$, $w$ and $T=\mathsf S_\sigma M_w$
denote the product rotation, the weight and the weighted shift.  The
explicit threshold model is recalled in Appendix~\ref{sec:torus-model}.  The
feature that drives the argument is the following.  The weight is built from
coordinate costs, and for an ordered pair $(x,y)$ a coordinate whose
threshold lies between $x_i$ and $y_i$ contributes a factor $e^{-c_i}$
to the cocycle ratio $F_k(y)/F_k(x)$.  Thus additional separating
coordinates can only decrease that ratio.  The construction of
\cite{OAIInv} arranges many such separations outside a finite window
while keeping the marginals of the comparison measures under uniform
$L^2$ control.  The consequences of the construction used in the rest of the
paper are collected in the next theorem.

\subsection{The imported estimates}\label{sec:imported}

In the torus construction, the integer parameters, coordinate blocks and
selected-time sets are chosen recursively without reference to the angles.
Once this recursion is fixed, an averaging argument with respect to the
product of the prescribed angle laws gives a set of angle vectors of
positive measure on which all the required conclusions hold, and we fix one
vector in that set.  Our integer $H_j$ is determined by
$\cA_1,\ldots,\cA_{j-1}$ alone, so it is available before the stage-$j$
integer choices and does not depend on any angle.
Appendix~\ref{app:II1-details} repeats the selection of \cite{OAIInv} inside
the candidate set $H_j\mathbb Z\cap[Q_j/2,Q_j]$, where $[Q_j/2,Q_j]$ is the
interval used in \cite{OAIInv}.  The estimates there for the phases
$\{n\theta_i\}$ use only the size of the selected times and a separation
condition between them, and hence survive this restriction.

Two kinds of measures on pairs of points occur.  The first are the limits
of orbit-graph measures, which in each torus coordinate are either diagonal
or spread over the triangle $\{s<t\}$.  The second are the testing
measures against which the convolution tail is integrated.

\begin{definition}\label{def:model-comparison}
Identify $X\times X=\T^{\N}\times\T^{\N}$ with
$\prod_{i\in\N}(\T\times\T)$, pairing the $i$th coordinates of $x$ and
$y$.  For a finite set $\mathcal I\subset\N$, let
$\lambda_{\mathcal I}=\bigotimes_i\lambda^{(i)}$ be the product measure
whose $i$th factor is
\[
   \lambda^{(i)}=\chi_{\{0\le s<t<1\}}\,ds\,dt\quad(i\in\mathcal I),
   \qquad
   \lambda^{(i)}=(s\mapsto(s,s))_*ds\quad(i\notin\mathcal I).
\]
We call $(x,y)$ \emph{ordered} if $x_i\le y_i$ for every $i$, where points
of $\T$ are represented in $[0,1)$.  Thus $\lambda_{\mathcal I}$ is
concentrated on ordered pairs and has total mass $2^{-|\mathcal I|}$.
\end{definition}

\begin{definition}\label{def:orbit-graph-column}
For an integer $n\ge0$, let
$\gamma_n^\sigma:X\to X\times X$ be
$\gamma_n^\sigma(x)=(x,\sigma^n x)$.  If $g\ge0$ is integrable, a measure
of the form
\[
      (\gamma_n^\sigma)_*(g\,d\mu)
\]
is called a \emph{weighted forward orbit-graph measure}.  By
Lemma~\ref{lem:orbit-pair}, if $E$ is an invariant projection then the
column identity for $E$ holds at almost every pair with respect to every
such measure.
\end{definition}

The quantitative assertions needed from the $\mathrm{II}_1$ construction
are the following.  In \cite{OAIInv}, the torus model is
Theorem~A.1; the approximation of the measures $\lambda_{\mathcal I}$ by
orbit graphs is Proposition~A.3; the testing measures $\beta_j$ and their
approximants are constructed in Proposition~A.8, using Lemma~A.7; and the
coefficient and tail estimates are those of Section~A.5 together with
Lemma~5.1 there.  The four clauses play different roles: \textup{(Q)} gives
quasinilpotence, \textup{(O)} passes the column identity from actual orbit
pairs to limiting pairs, \textup{(C)} supplies the measures used to test
the convolution, and \textup{(T)} makes the omitted tail small.  Lemma~5.1 of \cite{OAIInv} is already formulated
for arbitrary measurable vectors in the unit ball of $\ell^2(\Z)$, and the
projection columns enter only in the application made there.

\begin{theorem}[Estimates from the $\mathrm{II}_1$ construction]\label{thm:II1-estimates}
Let $X=\T^{\N}$ carry Haar probability measure $\mu$.  For each
$j\ge1$, prescribe a rule $\mathfrak H_j$ that assigns a positive integer
to every finite history $(\cA_1,\ldots,\cA_{j-1})$ of selected-time
sets.  Then the torus construction of \cite{OAIInv} may be carried out
recursively so that, with
\[
 H_j=\mathfrak H_j(\cA_1,\ldots,\cA_{j-1}),
 \qquad
 \cA_j\subset H_j\Z_{>0},
\]
the integer parameters and all selected-time sets are fixed before the angle
vector is chosen.  Let $\mathbb P$ denote the product of the absolutely
continuous angle laws used in \cite{OAIInv}.  Here $\mathbb P$ is only a
reference measure on the parameter space.  The integer parameters may be chosen so
that there is a Borel set $\Theta_{\rm good}$ of positive
$\mathbb P$-measure such that every $\theta\in\Theta_{\rm good}$ satisfies
the following conclusions simultaneously.
\begin{enumerate}
\item[\textup{(Q)}] The rotation and weight have the threshold form described in
Appendix~\ref{sec:torus-model}.  In particular,
$0<\theta_i<1$, $\sum_i\theta_i<\infty$, all the coordinate costs
$c_i$ are strictly positive, and
$1,\theta_1,\theta_2,\ldots$ are rationally independent.  The rotation
$\sigma$ is free and ergodic, the weighted shift
$T=\mathsf S_\sigma M_w$ is nonzero and quasinilpotent, and
$L^\infty(X)\rtimes_\sigma\Z$ is the hyperfinite $\mathrm{II}_1$ factor.

\item[\textup{(O)}] For every finite $\mathcal I\subset\N$ there is
$j_0(\mathcal I)$ such that, for $j\ge j_0(\mathcal I)$,
\[
 \lambda_{\mathcal I,j}
   =\frac1{|\cA_j|}\sum_{n\in\cA_j}
      (\gamma_n^\sigma)_*(W_{\mathcal I,j,n}\,d\mu),
 \qquad W_{\mathcal I,j,n}\ge0,
\]
is concentrated on ordered pairs, its two marginal densities have
$L^2(\mu)$ norms bounded by a constant $C_{\mathcal I}$ independent of
$j$, and
\[
       \lambda_{\mathcal I,j}\Rightarrow\lambda_{\mathcal I}.
\]

\item[\textup{(C)}] There are probability measures $\beta_j$ on $X\times X$, the
\emph{testing measures}, concentrated on ordered pairs, together with
measures $\beta_{j,\ell}$, their \emph{approximants}, such that
\[
      \beta_{j,\ell}\Rightarrow\beta_j\quad(\ell\to\infty),
      \qquad
      \beta_{j,\ell}\ll
      \sum_{\mathcal I\subseteq\{1,\ldots,\ell\}}\lambda_{\mathcal I}.
\]
The two marginals of every $\beta_j$ and every $\beta_{j,\ell}$ have
$L^2(\mu)$ densities with norms bounded by one constant $C_{\rm test}$,
independent of $j$ and $\ell$.

\item[\textup{(T)}] There are integers $K_j$, numbers $D_j\ge1$, measurable sets
$G_j\subseteq X\times X$ and a constant $c_0>0$ with the following
property.  The set $G_j$ depends only on the torus data and, on $G_j$,
\[
       F_r(x)\ge D_j^{-1},\qquad F_{-r}(y)\le D_j
       \qquad(1\le r\le K_j).
\]
The corresponding inequalities for the opposite signs are automatic from
$0<w\le1$.  The sets $G_j$ and all the numerical
data are independent of the vector fields $u,v$ introduced next.  If
\[
      u,v:X\longrightarrow\ell^2(\Z)
\]
are measurable, $\|u(x)\|,\|v(x)\|\le1$, and
$|u_0(x)|,|v_0(x)|>0$ almost everywhere, put
\[
   A_r(x,y)=\frac{u_r(x)}{F_r(x)},\qquad
   B_s(x,y)=F_{-s}(y)\,\overline{v_{-s}(y)}
\]
and
\[
   \Omega_j(u,v)=G_j\cap
   \{|u_0(x)|\ge1/j,\ |v_0(y)|\ge1/j\}.
\]
For every $j$, the retained coefficients satisfy
\[
   |A_r|,|B_r|\le D_j\quad(|r|\le K_j)
\]
on $\Omega_j(u,v)$.  If
\[
   \mathcal T_{j,n}
     =\sum_{\substack{r\in\Z:\ |r|>K_j\ \text{or}\ |n+r|>K_j}}
        A_rB_{-n-r},
       \qquad 0\le n\le2K_j,
\]
there is an integer $j_1$, depending only on the torus data, such that
for every $j\ge j_1$ and every admissible pair $u,v$,
\[
   \frac{1}{\eps(K_j,D_j,1/j)}
   \sum_{n=0}^{2K_j}
      \int_{\Omega_j(u,v)}|\mathcal T_{j,n}|\,d\beta_j
       \le\frac1j.
\]
For each fixed admissible pair $u,v$,
\[
   \beta_j(\Omega_j(u,v))\ge c_0
\]
for all sufficiently large $j$.  The retained-coefficient bounds hold for
every $j$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:II1-estimates} restates the quantitative construction in
Appendix~A of \cite{OAIInv}, with the two parameter refinements described
above.  Appendix~\ref{app:II1-details} gives the source pointers, verifies
the two parameter refinements, and derives the
form of \textup{(T)} used here.  The proof of the theorem is in
Subsection~\ref{app:verify-II1-estimates}.

\subsection{The algebra generated by the base shift}

\begin{proposition}
\label{prop:base-generates}
For the torus data of Theorem~\ref{thm:II1-estimates},
\[
       W^*(T)=L^\infty(X)\rtimes_\sigma\Z.
\]
Thus the base weighted shift generates the hyperfinite
$\mathrm{II}_1$ factor.
\end{proposition}

\begin{proof}
Since $T=\mathsf S_\sigma M_w$ and $w>0$ almost everywhere,
\[
       T^*T=M_w^2
\]
has zero kernel.  Hence the polar decomposition of $T$ has positive part
$M_w$ and unitary polar factor $\mathsf S_\sigma$.  Both therefore belong to
$W^*(T)$.  Let $\mathcal B_w$ be the $\sigma$-invariant $\sigma$-algebra
generated, modulo null sets, by the functions $w\circ\sigma^n$,
$n\in\Z$.  Then
\[
 W^*(T)=W^*\bigl(M_{L^\infty(\mathcal B_w)},\mathsf S_\sigma\bigr),
\]
so it remains to show that $\mathcal B_w$ is the full Borel $\sigma$-algebra of
$X=\T^\N$ modulo null sets.

Put $\mathcal H_w=L^2(\mathcal B_w)\subseteq L^2(X)$.  This space reduces
the Koopman unitary of $\sigma$.  The characters
$x\mapsto e^{2\pi i m\cdot x}$, $m\in\Z^{(\N)}$, form an orthonormal
eigenbasis for the Koopman unitary, and rational independence of
$1,\theta_1,\theta_2,\ldots$ makes their eigenvalues distinct.  Hence the
orthogonal projection onto $\mathcal H_w$, which commutes with the Koopman
unitary, is diagonal in this basis.  There is therefore a set
$\Lambda\subseteq\Z^{(\N)}$ such that
\[
       \mathcal H_w=\overline{\operatorname{span}}
          \{x\mapsto e^{2\pi i m\cdot x}:m\in\Lambda\}.
\]
Because $L^\infty(\mathcal B_w)$ is a unital $*$-algebra, $\Lambda$ is a
subgroup of $\Z^{(\N)}$.

We show that every coordinate vector $\delta_i$ belongs to $\Lambda$.  In
the threshold model write
\[
 f_i(t)=\exp\!\left(-c_i\chi_{[1-\theta_i,1)}(t)\right),
 \qquad
 w(x)=\prod_{r\ge1}f_r(x_r)
 \quad\text{almost everywhere}.
\]
The finite products converge to $w$ almost everywhere and are bounded by
one, so dominated convergence gives, for each fixed $i$,
\[
 \widehat w(\delta_i)
   =\widehat f_i(1)\prod_{r\ne i}\widehat f_r(0).
\]
Here
\[
 \widehat f_r(0)=1-(1-e^{-c_r})\theta_r,
\]
and the infinite product over $r\ne i$ is strictly positive because
\[
  0\le 1-\widehat f_r(0)\le\theta_r,
  \qquad \sum_r\theta_r<\infty.
\]
Moreover,
\[
 \widehat f_i(1)
   =(e^{-c_i}-1)\int_{1-\theta_i}^{1}e^{-2\pi it}\,dt\ne0,
\]
because $c_i>0$ and $0<\theta_i<1$.  Thus
$\widehat w(\delta_i)\ne0$.  Since $w\in L^2(\mathcal B_w)$, its Fourier
coefficients vanish outside $\Lambda$, and hence $\delta_i\in\Lambda$.
This holds for every $i$, so $\Lambda=\Z^{(\N)}$.  Therefore
$\mathcal H_w=L^2(X)$ and $\mathcal B_w$ is the full $\sigma$-algebra modulo
null sets.  The displayed equality for $W^*(T)$ now gives the result.
\end{proof}

The column identity is transferred twice in what follows: from orbit graphs
to the measures $\lambda_{\mathcal I}$, and from the $\lambda_{\mathcal I}$
to the testing measures $\beta_j$.  Both transfers use the next lemma.

\subsection{Column identities and weak limits}\label{sec:weak-limit-transfer}

Lemma~\ref{lem:orbit-pair} gives the column identity only for pairs of
points on a common orbit.  The measures that the tail estimate uses are
weak limits of orbit-graph measures, and the question is whether the
identity survives the limit.  Since the matrix coefficients of the
projection are merely measurable, weak convergence alone is not enough.
There is, however, one additional estimate: the two marginal densities are
uniformly bounded in $L^2$.  This prevents mass from concentrating on sets
of small measure, and the same $L^2$ bound passes to the weak limit.

\begin{lemma}\label{lem:compact-transfer}
Let $(Z_0,\omega)$ be a compact metrizable probability space (a one-point
space is allowed).  Set $Y=X\times Z_0$ and $\mathfrak m=\mu\otimes\omega$.
By a \emph{measurable field of projections} on $Y$ we mean a map
$y\mapsto E_y$ into the orthogonal projections of $B(\ell^2(\Z))$ whose
matrix entries $e_{ij}(y)=\langle E_ye_j,e_i\rangle$ are measurable.
Let $y\mapsto E_y$ be such a field, and let
$\widetilde F_k(x,z)=F_k(x)$.  We say that
$((x,z),(x',z'))\in Y\times Y$ is an \emph{$X$-ordered pair} if
$x_i\le x'_i$ for every $i$.

Let $F_k$ be the cocycle of the threshold weight in
Theorem~\ref{thm:II1-estimates}\textup{(Q)}.  Let $\beta_j$ be finite
positive measures on $Y\times Y$ concentrated on $X$-ordered pairs, and
suppose that $\beta_j\Rightarrow\beta$, where $\beta$ is also
concentrated on $X$-ordered pairs.  By Lemma~\ref{lem:crossing}, on such
pairs $\widetilde F_k(y')/\widetilde F_k(y)\le1$ for every $k$.  Suppose that, for
$r=1,2$, the marginal $\beta_j^{(r)}$ has density $g_j^{(r)}$ with respect
to $\mathfrak m$ and
\[
      \sup_j\|g_j^{(r)}\|_{L^2(\mathfrak m)}\le C_r<\infty.
\]
Suppose also that every $\beta_j$ satisfies
\begin{equation}\label{eq:comparison-coefficients-product}
 \sum_{k\in\Z}(\delta_{ak}-e_{ak}(y'))
      \frac{\widetilde F_k(y')}{\widetilde F_k(y)}e_{k0}(y)=0,
      \qquad a\in\Z,
\end{equation}
for $\beta_j$-almost every $(y,y')$.  Then each marginal $\beta^{(r)}$ has
an $L^2(\mathfrak m)$ density of norm at most $C_r$, and the column identity
\eqref{eq:comparison-coefficients-product} holds $\beta$-almost everywhere.
\end{lemma}

The proof, a truncation--Lusin--Tietze argument in which the uniform $L^2$
bounds prevent the marginals from concentrating on small sets, is given in
Appendix~\ref{app:weak-limits}.  In Section~\ref{sec:stability} the lemma is
applied twice in the proof of Proposition~\ref{prop:lift-testing}, first to
the lifted orbit graphs and then to the testing measures.

\section{Stability under adjoining a nonsingular dynamical system}\label{sec:stability}

Let $X=\T^{\N}$ and let $T=\mathsf S_\sigma M_w$ be the weighted shift of
Theorem~\ref{thm:II1-estimates}.  Let $(Z,\nu)$ be a compact metrizable
probability space and let $\rho:Z\to Z$ be invertible and nonsingular.  Put
\[
   \widehat T=\mathsf S_{\sigma\times\rho}M_{w\otimes1}.
\]

\begin{lemma}\label{lem:canonical-amplification}
There is a normal injective unital homomorphism
\[
 \Phi:L^\infty(X)\rtimes_\sigma\Z
       \longrightarrow L^\infty(X\times Z)\rtimes_{\sigma\times\rho}\Z
\]
such that
\[
 \Phi(a)=a\otimes1,\qquad
 \Phi(\mathsf S_\sigma)=\mathsf S_{\sigma\times\rho},\qquad
 \widehat T=\Phi(T).
\]
In the regular representations, $\Phi$ is the amplification
$x\mapsto1_{L^2(Z)}\otimes x$.
\end{lemma}

\begin{proof}
Under
\[
 L^2(X\times Z)\otimes\ell^2(\Z)
   \cong L^2(Z)\otimes\bigl(L^2(X)\otimes\ell^2(\Z)\bigr),
\]
one has
$\pi_{X\times Z}(a\otimes1)=1\otimes\pi_X(a)$ and
$\mathsf S_{\sigma\times\rho}=1\otimes\mathsf S_\sigma$.
\end{proof}

Because the weight is independent of $z$, the orbit products of $\widehat T$
are still $\widetilde F_k(x,z)=F_k(x)$.  Hence the norms of the powers, the
cocycle ratios, and the tail estimate of Theorem~\ref{thm:II1-estimates}
are unchanged.  Only the orbit approximation has to be reconsidered, because
the pair $(x,\sigma^nx)$ is replaced by
$((x,z),(\sigma^nx,\rho^nz))$.  To recover limiting pairs with the same
$Z$-coordinate, and hence to apply the tail estimate fiberwise in $z$, the
graph of $\rho^n$ must be close to the diagonal of $Z\times Z$ for the
selected times $n$.  This leads to the following condition on the graph measures $\kappa_{j,n}$.

\begin{definition}\label{def:diagonal-approximation}
We say that $\rho$ satisfies the \emph{diagonal approximation condition}
along the selected times $\cA_j$ if, for every $j$ and $n\in\cA_j$, there
is a finite positive measure $\kappa_{j,n}$ on $Z\times Z$ such that
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item $\kappa_{j,n}$ is supported on the graph of $\rho^n$;
\item both marginals of $\kappa_{j,n}$ are bounded above by $\nu$;
\item for every $\psi\in C(Z\times Z)$,
\[
 \sup_{n\in\cA_j}
 \left|
   \int_{Z\times Z}\psi\,d\kappa_{j,n}
   -\int_Z\psi(z,z)\,d\nu(z)
 \right|\longrightarrow0.
\]
\end{enumerate}
Thus the graph measures of the powers $\rho^n$ approach the diagonal
uniformly over the selected times.  The condition involves only
$(Z,\nu,\rho)$ and the sets $\cA_j$.
\end{definition}

\begin{lemma}\label{lem:lift-orbit-limits}
Assume that $\rho$ satisfies the diagonal approximation condition.  For a
finite $\mathcal I\subset\N$ and $j\ge j_0(\mathcal I)$, define
\[
  \widehat\lambda_{\mathcal I,j}
   =\frac1{|\cA_j|}\sum_{n\in\cA_j}
     \bigl((\gamma_n^\sigma)_*(W_{\mathcal I,j,n}\,d\mu)\bigr)
       \otimes\kappa_{j,n}.
\]
Then
\[
   \widehat\lambda_{\mathcal I,j}
      \Rightarrow \lambda_{\mathcal I}\otimes\Delta_Z.
\]
Moreover, the two marginals of
$\widehat\lambda_{\mathcal I,j}$ have uniformly bounded
$L^2(\mu\otimes\nu)$ densities.
\end{lemma}

\begin{proof}
It is enough first to test against functions of the form
$h(x,y)\psi(z,z')$, with
$h\in C(X\times X)$ and $\psi\in C(Z\times Z)$.  Put
\[
  m_{j,n}=(\gamma_n^\sigma)_*(W_{\mathcal I,j,n}\,d\mu),
  \qquad
  d=\int_Z\psi(z,z)\,d\nu(z).
\]
Then
\begin{align*}
 \left|\int h\psi\,d\widehat\lambda_{\mathcal I,j}
       -d\int h\,d\lambda_{\mathcal I,j}\right|
 &=\left|\frac1{|\cA_j|}\sum_{n\in\cA_j}\int h\,dm_{j,n}
     \Bigl(\int\psi\,d\kappa_{j,n}-d\Bigr)\right|\\
 &\le
 \|h\|_\infty
 \sup_{n\in\cA_j}
   \left|\int\psi\,d\kappa_{j,n}-d\right|
 \lambda_{\mathcal I,j}(X\times X).
\end{align*}
The masses $\lambda_{\mathcal I,j}(X\times X)$ are bounded because
$\lambda_{\mathcal I,j}\Rightarrow\lambda_{\mathcal I}$, while the
supremum tends to zero by \textup{(D3)}.  Property \textup{(O)} now gives
convergence on product functions, and the Stone--Weierstrass theorem gives
weak convergence on the product space.

For the marginals, \textup{(D2)} gives
\[
  \widehat\lambda_{\mathcal I,j}^{(r)}
     \le \lambda_{\mathcal I,j}^{(r)}\otimes\nu,
  \qquad r=1,2.
\]
Hence their densities are bounded pointwise by the corresponding marginal
densities of $\lambda_{\mathcal I,j}$, and the uniform $L^2$ bounds follow
from \textup{(O)}.
\end{proof}

\begin{proposition}
\label{prop:lift-testing}
Assume that $\rho$ satisfies the diagonal approximation condition.  If $E$ is an invariant
projection for $\widehat T$, then for every $j$ the column identity holds
$\beta_j\otimes\Delta_Z$-almost everywhere.
\end{proposition}

\begin{proof}
Fix a finite $\mathcal I$.  By \textup{(D1)}, every summand of
$\widehat\lambda_{\mathcal I,j}$ is supported on a weighted forward orbit
graph of $(\sigma\times\rho)^n$, and its first marginal is absolutely
continuous with respect to $\mu\otimes\nu$.  Lemma~\ref{lem:orbit-pair}
therefore gives the column identity almost everywhere for every summand.
Lemma~\ref{lem:lift-orbit-limits} gives both
\[
   \widehat\lambda_{\mathcal I,j}
       \Rightarrow\lambda_{\mathcal I}\otimes\Delta_Z
\]
and the uniform $L^2$ bounds on its marginals.  Lemma~\ref{lem:compact-transfer}
then passes the column identity to
$\lambda_{\mathcal I}\otimes\Delta_Z$.

Now fix $j$.  By \textup{(C)}, each $\beta_{j,\ell}$ is absolutely
continuous with respect to a finite sum of the $\lambda_{\mathcal I}$, so
$\beta_{j,\ell}\otimes\Delta_Z$ satisfies the column identity.  Its two
marginals have the same uniform $L^2$ bounds as those of
$\beta_{j,\ell}$.  Since
\[
       \beta_{j,\ell}\otimes\Delta_Z
          \Rightarrow\beta_j\otimes\Delta_Z,
\]
one more application of Lemma~\ref{lem:compact-transfer} gives the assertion.
\end{proof}

The stability theorem uses the torus construction only through
\textup{(Q)}--\textup{(T)} of Theorem~\ref{thm:II1-estimates}, and the
auxiliary dynamical system only through diagonal approximation and ergodicity of the
product action.

\begin{theorem}[Stability under a nonsingular product]\label{thm:stability}
Let the torus data $(\sigma,w)$, the selected times $\cA_j$, the testing
measures and the tail data satisfy \textup{(Q)}--\textup{(T)} of
Theorem~\ref{thm:II1-estimates}.  Let $(Z,\nu)$ and $\rho$ be as above.
Suppose that $\rho$ satisfies the diagonal approximation condition of
Definition~\ref{def:diagonal-approximation},
and that $\sigma\times\rho$ is free and ergodic.  Then
\[
       \widehat T=\mathsf S_{\sigma\times\rho}M_{w\otimes1}
\]
is nonzero and quasinilpotent, and its only invariant projections in
$L^\infty(X\times Z)\rtimes_{\sigma\times\rho}\Z$ are $0$ and $I$.
\end{theorem}

\begin{proof}
The orbit products of $\widehat T$ are
$\widetilde F_k(x,z)=F_k(x)$, so $\widehat T$ is nonzero and
quasinilpotent by Theorem~\ref{thm:II1-estimates}\textup{(Q)}.  Suppose
that $E$ is a nonzero proper invariant projection.  Since $X\times Z$ is
non-atomic and $\sigma\times\rho$ is ergodic, Lemma~\ref{lem:strictdiag}
gives
\[
        0<e_{00}(x,z)<1
\]
for almost every $(x,z)$.

Proposition~\ref{prop:lift-testing} gives the column identity for
$\beta_j\otimes\Delta_Z$ for every $j$.

For $z\in Z$ set
\[
    u_z(x)=E_{(x,z)}e_0,\qquad
    v_z(y)=(I-E_{(y,z)})e_0.
\]
These are unit-ball vector fields and their zeroth coordinates are nonzero
almost everywhere.  Let $G_j,K_j,D_j,c_0$ be the data in
Theorem~\ref{thm:II1-estimates}\textup{(T)}, and define
\[
 \widetilde\Omega_j=
 \{(x,y,z):(x,y)\in G_j,\ e_{00}(x,z)\ge1/j,
                    \ 1-e_{00}(y,z)\ge1/j\}.
\]
We regard $\beta_j\otimes\nu$ as a measure on triples $(x,y,z)$, that is,
on pairs $((x,z),(y,z))$ with equal $Z$-coordinate.  This is the measure
$\beta_j\otimes\Delta_Z$ of Proposition~\ref{prop:lift-testing}.  Taking the constant fields $u=v=e_0$ in \textup{(T)} gives
$\beta_j(G_j)\ge c_0$ for all sufficiently large $j$.  The cutoff
$e_{00}(x,z)\ge1/j$ removes the set
$\{(x,y,z):e_{00}(x,z)<1/j\}$, whose $\beta_j\otimes\nu$-measure is
\[
   \int_Z\beta_j^{(1)}\{x:e_{00}(x,z)<1/j\}\,d\nu(z).
\]
For almost every $z$ the inner set has $\mu$-measure tending to zero,
because $e_{00}>0$ almost everywhere.  By the uniform $L^2$ bound on
$\beta_j^{(1)}$, its $\beta_j^{(1)}$-measure tends to zero as well, and by
dominated convergence so does the integral.  The same holds for the second
cutoff.  Hence
\[
   (\beta_j\otimes\nu)(\widetilde\Omega_j)\ge \frac{c_0}{2}
\]
for all sufficiently large $j$.  The coefficient bounds of \textup{(T)} hold for every $j$, and its tail
estimate holds for all sufficiently large $j$, uniformly over the vector
fields.  Write $\widetilde{\mathcal T}_{j,n}(x,y,z)$ for the tail
$\mathcal T_{j,n}$ formed with the fields $u_z,v_z$.  Applying the tail
estimate to $u_z,v_z$ for each $z$ and integrating in $z$ gives
the same retained-coefficient bounds on $\widetilde\Omega_j$ and
\[
 \frac1{\eps(K_j,D_j,1/j)}
 \sum_{n=0}^{2K_j}\int_{\widetilde\Omega_j}
      |\widetilde{\mathcal T}_{j,n}|\,d(\beta_j\otimes\nu)
 \le\frac1j\longrightarrow0.
\]
On the other hand, the column identity just proved, together with the $T_y$-invariance of
$\operatorname{ran}E_{(y,z)}$, gives the exact scalar
convolution of Lemma~\ref{lem:exact-convolution} on
$\widetilde\Omega_j$.  Theorem~\ref{thm:one-column-obstruction} therefore
gives the opposite lower bound
\[
 \frac{c_0}{2}\eps(K_j,D_j,1/j)
 \le \sum_{n=0}^{2K_j}\int_{\widetilde\Omega_j}
      |\widetilde{\mathcal T}_{j,n}|\,d(\beta_j\otimes\nu),
\]
a contradiction for large $j$.
\end{proof}

\begin{remark}\label{rem:sanity-checks}
Diagonal approximation is sufficient, but we do not know whether it is
necessary.  In particular, it is not clear whether the same conclusion holds
for an ergodic or mildly mixing auxiliary dynamical system with no rigidity
along the selected times.  Our proof uses diagonal approximation to carry the
orbit-graph column identity to the product testing measure
$\beta_j\otimes\Delta_Z$.

Ergodicity of $\sigma\times\rho$, on the other hand, is necessary for
the conclusion as stated.  If the product action has a
nontrivial invariant measurable set $B\subset X\times Z$, then the diagonal
projection $\chi_B$ lies in the crossed product and reduces
$\widehat T$.  For example, if $\rho$ is the identity on a nontrivial space $Z$, this
gives the diagonal projections
$\chi_{X\times A}$ for measurable $A\subseteq Z$ of measure strictly between
zero and one.  In the proof, ergodicity enters through
Lemma~\ref{lem:strictdiag}, which gives $0<e_{00}<1$ almost everywhere.
\end{remark}

\section{The odometer realization}\label{sec:crossed-product-realizations}

Fix a hyperfinite factor $\mathscr M$ of type $\mathrm{II}_\infty$ or
$\mathrm{III}$.  The auxiliary dynamical system $(Z,\nu,\rho)$ must satisfy three
requirements: diagonal approximation along the selected times, ergodicity of
$\sigma\times\rho$, and realization of $\mathscr M$ as the crossed product
by $\sigma\times\rho$.  An odometer meets the first requirement, because a power whose exponent is
a multiple of a place value changes only one digit, apart from carries.  We represent $\mathscr M$ by
a binary tail relation (Subsection~\ref{sec:binary-model}), insert large
uniform digits (Subsection~\ref{sec:interleave}), and then arrange
ergodicity of the product (Subsection~\ref{sec:exceptional}).  The binary
measure need not be a product measure, since hyperfinite type
$\mathrm{III}$ relations need not be of product type.

\subsection{A binary tail model for the measured relation}\label{sec:binary-model}

Let
\[
        Y=\{0,1\}^{\N}
\]
and let $\mathcal R_0$ denote tail equivalence: two binary sequences are
related when they agree from some coordinate onward.  For a countable
measured equivalence relation $\mathcal R$ on a standard probability space
$(Y,\eta)$, we write $W^*(Y,\eta,\mathcal R)$ for its Feldman--Moore von
Neumann algebra, the von Neumann algebra generated by $L^\infty(Y,\eta)$
and the partial isometries implementing the partial Borel bijections whose
graphs lie in $\mathcal R$ \cite{FM77}.  When $\mathcal R$ is the orbit
relation of a free nonsingular transformation $\tau$, this algebra is the
group--measure--space crossed product $L^\infty(Y,\eta)\rtimes_\tau\Z$
\cite[Part~II]{FM77}.  This is how the crossed product in the Main Theorem
will be identified.  A measured relation is of type $\mathrm{II}_1$,
$\mathrm{II}_\infty$ or $\mathrm{III}$ according to the type of its Feldman--Moore
algebra.  For the non-atomic ergodic relations considered here, it is of
type II exactly when its measure class contains an invariant
$\sigma$-finite measure, which is finite in type $\mathrm{II}_1$ and
infinite in type $\mathrm{II}_\infty$.  Two measured equivalence
relations are \emph{orbit equivalent} if a measure-class preserving
isomorphism between their underlying spaces sends almost every equivalence
class onto an equivalence class.

The associated flow of Section~\ref{sec:prelim} extends from
transformations to relations as follows.  The \emph{Radon--Nikodym cocycle}
of $(Y,\eta,\mathcal R)$ is the function $D:\mathcal R\to(0,\infty)$
such that, for every partial Borel bijection $\phi$ with graph in
$\mathcal R$, $D(y,\phi y)$ is the Radon--Nikodym derivative of
$\eta\circ\phi$ with respect to $\eta$ at $y$.  It satisfies
$D(x,z)=D(x,y)D(y,z)$, and for the orbit relation of $\tau$ it is
$D(y,\tau^ny)=(\tau^n)'(y)$.  The \emph{Maharam relation} of
$(Y,\eta,\mathcal R)$ is the relation on $Y\times\R$ in which $(x,s)$ and
$(y,t)$ are related when $x\mathrel{\mathcal R}y$ and $t=s-\log D(x,y)$.
Translation in the real coordinate acts on the algebra of bounded
functions constant on the classes of the Maharam relation, and this action
is the \emph{associated flow} of $(Y,\eta,\mathcal R)$.  For the orbit
relation of a nonsingular transformation $\tau$, the classes of the Maharam
relation are the orbits of $\tau^{\mathrm M}$, so this agrees with the
associated flow of $\tau$.  The associated flow depends only on the orbit
equivalence class of the relation.  It also determines whether the relation
is semifinite, since it is the translation flow of $\R$ on itself exactly when
the measure class contains an invariant measure \cite{Kri76,CT77}.  We use
the following standard realization and classification facts.

\begin{theorem}[Realization and classification]\label{thm:relation-input}
Let $\mathscr M$ be a hyperfinite factor of type $\mathrm{II}_\infty$ or
III with separable predual.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a non-atomic probability measure $\eta$ on
$Y=\{0,1\}^{\N}$, quasi-invariant and ergodic for binary tail equivalence
$\mathcal R_0$, such that
\[
      W^*(Y,\eta,\mathcal R_0)\cong\mathscr M.
\]
\item All ergodic hyperfinite measured equivalence relations of type
$\mathrm{II}_\infty$ are orbit equivalent.
\item Two ergodic hyperfinite measured equivalence relations of type $\mathrm{III}$ are
orbit equivalent if and only if their associated flows are conjugate.
\item Orbit-equivalent measured equivalence relations have isomorphic
Feldman--Moore von Neumann algebras.
\end{enumerate}
\end{theorem}

Clause \textup{(i)} uses the realization of hyperfinite factors by
Krieger factors together with the fact that every ergodic nonsingular
transformation of a non-atomic standard probability space is orbit
equivalent to binary tail equivalence with respect to a suitable
quasi-invariant measure.  For the factor-classification background see
Connes \cite{Con76}, Haagerup \cite{Haa87}, and Blackadar
\cite[Theorem~IV.2.7.4]{Bla}; for the orbit-equivalence realization see
Krieger \cite{Kri69}, Hamachi--Osikawa \cite{HO81}, and Schmidt
\cite[\S8]{Sch77}.
The binary odometer generates $\mathcal R_0$ modulo the two exceptional
orbits of eventually constant sequences, which are $\eta$-null.  Clause
\textup{(ii)} is Krieger's extension \cite{Kri69} of Dye's theorem
\cite{Dye59}; clause \textup{(iii)} is Krieger's classification theorem
\cite{Kri76}; and clause \textup{(iv)} is part of the Feldman--Moore
construction \cite{FM77}.

\subsection{Interleaving uniform digits}\label{sec:interleave}

Fix the binary tail model $(Y,\eta,\mathcal R_0)$ from
Theorem~\ref{thm:relation-input}\textup{(i)}.  The uniform digit $U_j$
inserted at stage $j$ serves two purposes.  The selected powers $\rho^n$,
whose exponents are multiples of the place value of $U_j$, change only $U_j$
outside a set of small measure, while averaging over $U_j$ confines any
Maharam eigenvalue to a small neighborhood of the corresponding torsion
subgroup.  The no-carry and
eigenvalue arguments therefore use the same recursion.

We construct positive integers $B_j$ and the selected times $\cA_j$
recursively before choosing the torus angle vector.  Suppose $B_1,\ldots,B_{j-1}$ have been fixed.  Define
\begin{equation}\label{eq:odometer-place-value}
       H_j=2^j\prod_{i<j}B_i;
\end{equation}
this will be the place value of the digit $U_j$ inserted below.  Take $H_j$
as the prescribed integer of stage $j$ in Theorem~\ref{thm:II1-estimates}.
The selection of times in that theorem is deterministic
(Appendix~\ref{app:II1-details}) and gives a finite set
\[
        \cA_j\subset H_j\Z_{>0}.
\]
For $n\in\cA_j$ put
\[
        q_j(n)=\frac{n}{H_j}\in\N.
\]
Let $B_j$ be the least integer satisfying
\begin{equation}\label{eq:digit-size-choice}
       B_j\ge \max\left\{2,
          j^2\max\Bigl(1,\max_{n\in\cA_j}q_j(n)\Bigr)\right\}.
\end{equation}
Thus the integer recursion is deterministic: all $H_j$, $\cA_j$ and $B_j$
are fixed independently of the angle variables of the torus construction.

Set
\[
  \mathcal U_j=\{0,1,\ldots,B_j-1\},\qquad
  Z=Y\times\prod_{j\ge1}\mathcal U_j,
  \qquad
  \nu=\eta\otimes\bigotimes_{j\ge1}u_j,
\]
where $u_j$ is normalized counting measure on $\mathcal U_j$.  Write a point as
\[
      (b_1,U_1,b_2,U_2,\ldots),
      \qquad b_j\in\{0,1\}.
\]
Regard these as the digits of a mixed-radix integer, listed from least to
most significant, with bases $2,B_1,2,B_2,\ldots$, and let $\rho$ be the
map that adds one with carry: it increases the first digit that is not
maximal by one and resets all earlier digits to zero.  The place value of
the digit $U_j$, the number of configurations of the digits preceding it,
is the integer $H_j$ of \eqref{eq:odometer-place-value}.

The map $\rho$ is undefined only at the sequence all of whose digits are
maximal, and its inverse only at the sequence all of whose digits are
minimal.  The tail classes of these two sequences, consisting of the
eventually maximal and eventually minimal sequences, form a countable set,
which is $\nu$-null because $\eta$ is non-atomic, and we extend $\rho$ by the
identity there.  Off this set, two sequences that agree beyond position
$N$ differ by adding an integer smaller than the place value of position
$N+1$, so they lie on one $\rho$-orbit.  Conversely, $\rho$ changes only
finitely many digits.  Thus the orbit relation of $\rho$ is the tail
relation of the mixed-radix sequence, which under the displayed product
identification is
\[
       \mathcal R_0\times\mathcal R_U,
\]
where $\mathcal R_U$ is tail equivalence on $\prod_j\mathcal U_j$.  The measure
$\nu$ is quasi-invariant for this relation, since $\eta$ is quasi-invariant
for $\mathcal R_0$ and the product of the uniform measures is invariant for
$\mathcal R_U$.  Hence $\rho$ is nonsingular.  It is free, because adding
a nonzero integer changes every sequence outside the exceptional set.

\begin{lemma}\label{lem:uniform-digit-principle}
For $n\in\cA_j$ define
\[
   \mathcal C_{j,n}
      =\{z\in Z:U_j(z)+q_j(n)<B_j\},
   \qquad
   \kappa_{j,n}=(\operatorname{id},\rho^n)_*
                     (\nu|_{\mathcal C_{j,n}}).
\]
Then
\[
     \nu(Z\setminus\mathcal C_{j,n})
        =\frac{q_j(n)}{B_j}\le j^{-2}.
\]
On $\mathcal C_{j,n}$ the power $\rho^n$ changes only the digit $U_j$, by
$U_j\mapsto U_j+q_j(n)$, and has Radon--Nikodym derivative one.  The
measures $\kappa_{j,n}$ therefore satisfy the diagonal approximation
condition of Definition~\ref{def:diagonal-approximation}.
\end{lemma}

\begin{proof}
Adding $H_j$ to a mixed-radix integer adds one to the digit $U_j$, whose
place value is $H_j$, and leaves the lower digits unchanged.  It changes a
higher digit only if a carry leaves $U_j$.  Hence adding
$n=q_j(n)H_j$ changes only $U_j$ whenever
$U_j+q_j(n)<B_j$.  Uniformity of $U_j$ gives
\[
   \nu(Z\setminus\mathcal C_{j,n})=q_j(n)/B_j\le j^{-2}.
\]
A change of $U_j$ alone preserves $\nu$.  Thus $\kappa_{j,n}$ is supported
on the graph of $\rho^n$, its first marginal is
$\nu|_{\mathcal C_{j,n}}\le\nu$, and its second is
$\nu|_{\rho^n\mathcal C_{j,n}}\le\nu$.  This proves
\textup{(D1)} and \textup{(D2)}.

For \textup{(D3)}, note that $Z$ is a product of finite spaces, so cylinder
functions are uniformly dense in $C(Z)$.  It therefore
suffices, by Stone--Weierstrass, to test functions
$\psi(z,z')=a(z)b(z')$ with $a,b$ cylinder functions.  For all sufficiently
large $j$, neither $a$ nor $b$ depends on the digit $U_j$.  Hence on
$\mathcal C_{j,n}$,
\[
       a(z)b(\rho^nz)=a(z)b(z)
       \qquad(n\in\cA_j).
\]
Consequently
\[
 \sup_{n\in\cA_j}
 \left|
   \int\psi\,d\kappa_{j,n}-\int_Z\psi(z,z)\,d\nu(z)
 \right|
 \le \|a\|_\infty\|b\|_\infty j^{-2}\longrightarrow0.
\]
Uniform approximation gives the same conclusion for every
$\psi\in C(Z\times Z)$, proving \textup{(D3)}.
\end{proof}

\begin{lemma}
\label{lem:uniform-flow-preservation}
The uniform tail relation contributes no Radon--Nikodym cocycle.  Consequently
the associated flow of $\rho$ is isomorphic to the associated flow of
$(Y,\eta,\mathcal R_0)$.
\end{lemma}

\begin{proof}
The Radon--Nikodym cocycle of
$\mathcal R_0\times\mathcal R_U$ depends only on the binary coordinate,
because $\mathcal R_U$ preserves the product of the uniform measures.  The
relation $\mathcal R_U$ is ergodic.  Indeed, let
$f\in L^2(\prod_j\mathcal U_j)$ be invariant under changing finitely many digits and
assume $\int f=0$.  Since $f$ is invariant under changes of the first $J$
digits, it equals its average over those digits and so does not depend on
them.  Hence $f$ is orthogonal to every mean-zero function of the first $J$
digits.  Together with $\int f=0$, it
is orthogonal to every function of those digits.  Cylinder functions are
dense in $L^2$, so $f=0$.  Now let $g$ be a bounded function on
$Z\times\R$ that is constant on the classes of the Maharam relation of
$\mathcal R_0\times\mathcal R_U$.  Changing finitely many digits $U_j$ does
not change the Radon--Nikodym cocycle, so for almost every $(y,t)$ the
function $u\mapsto g(y,u,t)$ is $\mathcal R_U$-invariant, hence constant.
Thus $g$ does not depend on $u$, and the remaining invariance condition says
that $g$, as a function on $Y\times\R$, is constant on the classes of the
Maharam relation of $(Y,\eta,\mathcal R_0)$.  The two invariant algebras
therefore coincide, with the same translation action in the real
coordinate.
\end{proof}

Ergodicity of the product is governed by the following Fourier criterion,
which also identifies its associated flow.

\begin{lemma}\label{lem:torus-product-criterion}
Let $\sigma:X=\T^{\N}\to X$, $\sigma(x)=x+\theta$, be the product rotation
from Theorem~\ref{thm:II1-estimates}, and let $\rho:Z\to Z$ be ergodic and
nonsingular.  Suppose that, for every nonzero finitely supported
$m\in\Z^{(\N)}$, the eigenvalue equation for the Maharam extension,
\[
 c\circ\rho^{\mathrm M}=e^{-2\pi i m\cdot\theta}c,
 \qquad c\in L^\infty(Z\times\R),
\]
has only the zero solution.  Then $\sigma\times\rho$ is free and ergodic,
and its associated flow is isomorphic to the associated flow of $\rho$.
\end{lemma}

\begin{proof}
Freeness follows from the freeness of $\sigma$, because
$(\sigma\times\rho)^n(x,z)=(x,z)$ with $n\ne0$ forces $\sigma^nx=x$, which
happens only on a null set.  To prove ergodicity it is enough to consider a
bounded invariant function $F$ on $X\times Z$.  For a finitely supported
$m\in\Z^{(\N)}$ let
$\widehat F_m(z)=\int_XF(x,z)e^{-2\pi im\cdot x}\,d\mu(x)$ be its $m$th
torus Fourier coefficient.  Invariance of $F$ gives
\[
   \widehat F_m\circ\rho=e^{-2\pi i m\cdot\theta}\widehat F_m.
\]
For $m\ne0$, the bounded function $\widehat F_m$, viewed as a function on
$Z\times\R$ independent of the second coordinate, would solve the
displayed equation of the lemma, so $\widehat F_m=0$.  The zero
coefficient is $\rho$-invariant, hence constant by ergodicity of $\rho$.
Thus $F$ is constant.

Since $\sigma$ preserves Haar measure,
$(\sigma\times\rho)^{\mathrm M}=\sigma\times\rho^{\mathrm M}$.  Applying
the same Fourier argument to bounded
$(\sigma\times\rho)^{\mathrm M}$-invariant functions on
$X\times Z\times\R$ shows that they do not depend on $x$, that is,
\[
 L^\infty(X\times Z\times\R)^{(\sigma\times\rho)^{\mathrm M}}
   =1\otimes L^\infty(Z\times\R)^{\rho^{\mathrm M}}.
\]
This identification intertwines translation in the Maharam coordinate, and
therefore identifies the associated flows.
\end{proof}

\subsection{The exceptional eigenvalue set}\label{sec:exceptional}

By Lemma~\ref{lem:torus-product-criterion}, the product $\sigma\times\rho$
is ergodic, with the associated flow of $\rho$, provided no number
$e^{-2\pi im\cdot\theta}$ with $m\ne0$ is an eigenvalue of
$\rho^{\mathrm M}$ with a bounded eigenfunction.  The possible eigenvalues
of $\rho^{\mathrm M}$ lie in a Haar-null set determined by the integers
$H_j,B_j$.  The angle vector $\theta$ will then be chosen so that
$m\cdot\theta\bmod1$ avoids this set for every $m\ne0$.  For $\gamma\in\T$ put
\[
 a_j(\gamma)=\frac1{B_j}\sum_{u=0}^{B_j-1}
                 e^{2\pi i uH_j\gamma}.
\]

\begin{lemma}
\label{lem:odometer-eigenvalues}
If a nonzero function $c\in L^\infty(Z\times\R)$ satisfies
\[
       c\circ\rho^{\mathrm M}=e^{-2\pi i\gamma}c,
\]
then
\[
       |a_j(\gamma)|\longrightarrow1,
       \qquad
       B_j\,\|H_j\gamma\|_{\T}\longrightarrow0.
\]
Consequently all such $\gamma$ lie in the Haar-null set
\[
 \Lambda_0=\bigcup_{J\ge1}\bigcap_{j\ge J}
       \{\gamma\in\T:\|H_j\gamma\|_{\T}\le B_j^{-1}\}.
\]
\end{lemma}

\begin{proof}
Take a common conull set on which the eigenvalue equation holds for every
integer iterate.  For almost every $t$, the section $c_t(z)=c(z,t)$ belongs
to $L^2(Z,\nu)$.  Changing $U_j=u$ to $U_j=u'$ is the power
$(u'-u)H_j$ of $\rho$ and has Radon--Nikodym derivative one.  Hence, for
almost every choice of the other coordinates,
\[
 c_t(\ldots,u',\ldots)
   =e^{-2\pi i(u'-u)H_j\gamma}c_t(\ldots,u,\ldots).
\]
Let $P_j^{U}$ be the orthogonal projection in $L^2(Z,\nu)$ obtained by
averaging over $U_j$, and let $P_j^{<}$ be the orthogonal projection onto
the closed subspace of functions depending only on the digits preceding
$U_j$.  The displayed identity gives
\[
       \|P_j^{U}c_t\|_2=|a_j(\gamma)|\,\|c_t\|_2,
       \qquad P_j^{<}=P_j^{<}P_j^{U}.
\]
The subspaces $\operatorname{ran}P_j^{<}$ increase with $j$, and their
union contains all cylinder functions, which are dense in $L^2(Z,\nu)$.
Therefore $P_j^{<}\to I$ strongly.  For a nonzero section $c_t$ this forces
$|a_j(\gamma)|\to1$.

The geometric-series formula gives
\[
 |a_j(\gamma)|
 =\frac{|\sin(\pi B_jd_j)|}
        {B_j|\sin(\pi d_j)|},
 \qquad d_j=\|H_j\gamma\|_{\T},
\]
where the quotient is interpreted as $1$ when $d_j=0$.  If
$|a_j(\gamma)|\to1$, then first $d_j\to0$, since otherwise the denominator is of
order $B_j$ along a subsequence while the numerator is at most one.  Put
$s_j=B_jd_j$.  Since $\sin(\pi d_j)/(\pi d_j)\to1$, we have
\[
 |a_j(\gamma)|
   =\frac{|\sin(\pi s_j)|}{\pi s_j}\,(1+o(1)).
\]
The function $s\mapsto |\sin(\pi s)|/(\pi s)$, with value $1$ at $0$, is
strictly less than one for every $s>0$ and is uniformly bounded below one
on every set $s\ge\varepsilon>0$.  Hence $|a_j(\gamma)|\to1$ forces
$s_j=B_jd_j\to0$.  This proves the second claim.  Finally multiplication
by $H_j$ preserves Haar measure on $\T$, so
\[
 m_\T\{\gamma:\|H_j\gamma\|_{\T}\le B_j^{-1}\}=2/B_j\to0.
\]
Each tail intersection in the definition of $\Lambda_0$ therefore has Haar
measure zero, and so does $\Lambda_0$.
\end{proof}

\begin{lemma}\label{lem:avoid-null}
Let $\mathbb P$ be the reference product measure on the angle intervals
used in Appendix~\ref{app:angle-selection}.  Its coordinate measures are
absolutely continuous.  The set
\[
   \Theta_{\rm exc}=\{\theta:\ m\cdot\theta\bmod1\in\Lambda_0
                     \text{ for some nonzero finitely supported }m\}
\]
has $\mathbb P$-measure zero.
\end{lemma}

\begin{proof}
Fix a nonzero finitely supported $m$ and a coordinate $i$ with $m_i\ne0$.
For fixed values of the other coordinates, $\theta\mapsto m\cdot\theta
\bmod1$ is an affine map of $\theta_i$ with nonzero slope, which carries
an absolutely continuous measure on an interval to an absolutely continuous
measure on $\T$.  By Fubini's theorem the push-forward of $\mathbb P$ under
$\theta\mapsto m\cdot\theta\bmod 1$ is absolutely continuous, so the
preimage of the Haar-null set $\Lambda_0$ has $\mathbb P$-measure zero.  There are
countably many $m$.
\end{proof}

By Theorem~\ref{thm:II1-estimates}, once the integer data and selected
times have been fixed, the admissible set $\Theta_{\rm good}$ has positive
$\mathbb P$-measure, and the preceding lemma removes from it only a
$\mathbb P$-null set.  We may therefore fix an angle vector
\[
        \theta\in\Theta_{\rm good}\setminus\Theta_{\rm exc}.
\]

\begin{theorem}[Odometer realization]\label{thm:odometer-realization}
Let $\mathscr M$ be hyperfinite of type $\mathrm{II}_\infty$ or $\mathrm{III}$ with
separable predual.  The odometer $\rho:Z\to Z$ constructed above is
nonsingular and, together with the torus data $(\sigma,w)$ of
Theorem~\ref{thm:II1-estimates} given by the angle vector $\theta$ fixed
above, has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rho$ satisfies the diagonal approximation condition along the
selected times $\cA_j$;
\item $\sigma\times\rho$ is free and ergodic;
\item the associated flow of $\sigma\times\rho$ is isomorphic to the
associated flow of $\mathcal R_0$;
\item
\[
       L^\infty(X\times Z)\rtimes_{\sigma\times\rho}\Z
          \cong\mathscr M.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Assertion \textup{(i)} is Lemma~\ref{lem:uniform-digit-principle}.  The mixed-radix tail relation is the product
$\mathcal R_0\times\mathcal R_U$ and is ergodic.  Indeed, if a set is
invariant under the product relation, Fubini first makes its sections
$\mathcal R_U$-invariant and hence null or conull, and then makes the
resulting indicator on the binary coordinate $\mathcal R_0$-invariant.
Thus $\rho$ is ergodic.  By
Lemma~\ref{lem:odometer-eigenvalues} and the choice of $\theta$ after
Lemma~\ref{lem:avoid-null},
no number $e^{-2\pi im\cdot\theta}$ with $m\ne0$ is an eigenvalue of
$\rho^{\mathrm M}$ with a bounded eigenfunction.
Lemma~\ref{lem:torus-product-criterion} therefore
gives \textup{(ii)} and identifies the associated flow of
$\sigma\times\rho$ with that of $\rho$.  Lemma~\ref{lem:uniform-flow-preservation}
then gives \textup{(iii)}.

The orbit relation $\mathcal R_{\sigma\times\rho}$ is ergodic and
hyperfinite.  Suppose first that $\mathscr M$ is of type
$\mathrm{II}_\infty$.  Then $(Y,\eta,\mathcal R_0)$ is of type
$\mathrm{II}_\infty$, so there is an infinite $\mathcal R_0$-invariant
measure $\eta_\infty$ equivalent to $\eta$.  Then
\[
   \nu_\infty=\eta_\infty\otimes\bigotimes_{j\ge1}u_j
\]
is an infinite invariant measure for the orbit relation of $\rho$, and
$\mu\otimes\nu_\infty$ is an infinite invariant measure for
$\mathcal R_{\sigma\times\rho}$.  There cannot also be a finite invariant
measure in the same measure class, because the Radon--Nikodym derivative of one
invariant measure with respect to another is invariant under the ergodic
relation and therefore constant almost everywhere.  Thus
$\mathcal R_{\sigma\times\rho}$ is of type $\mathrm{II}_\infty$, and
Theorem~\ref{thm:relation-input}\textup{(ii)} makes it orbit
equivalent to $\mathcal R_0$.

If $\mathscr M$ is of type $\mathrm{III}$, then $(Y,\eta,\mathcal R_0)$ is of type
$\mathrm{III}$, and assertion \textup{(iii)} says that $\mathcal R_{\sigma\times\rho}$
has the same associated flow.  Since the associated flow determines
whether a relation is semifinite, $\mathcal R_{\sigma\times\rho}$ is of
type $\mathrm{III}$ as well, and
Theorem~\ref{thm:relation-input}\textup{(iii)} gives orbit
equivalence with $\mathcal R_0$.  In either case,
Theorem~\ref{thm:relation-input}\textup{(iv)} identifies the two
Feldman--Moore algebras.  The Feldman--Moore algebra of
$\mathcal R_{\sigma\times\rho}$ is the crossed product by the free
transformation $\sigma\times\rho$, and
Theorem~\ref{thm:relation-input}\textup{(i)} identifies that of $\mathcal R_0$ with
$\mathscr M$.  This proves \textup{(iv)}.
\end{proof}

\begin{proof}[Completion of the proof of the Main Theorem]
For the hyperfinite $\mathrm{II}_1$ factor take $Z$ to be a point.  The
conditions of Theorem~\ref{thm:stability} are then automatic, so that theorem
applied to the torus data of Theorem~\ref{thm:II1-estimates} gives the
required operator.  For type $\mathrm{II}_\infty$ or $\mathrm{III}$ use
Theorem~\ref{thm:odometer-realization} and then
Theorem~\ref{thm:stability}.  In both cases the resulting operator is
$\widehat T=\mathsf S_{\sigma\times\rho}M_{w\otimes1}=\Phi(T)$.

By Proposition~\ref{prop:base-generates}, $W^*(T)$ is the hyperfinite
$\mathrm{II}_1$ factor $L^\infty(X)\rtimes_\sigma\Z$.  Since $\Phi$ is
normal and injective (Lemma~\ref{lem:canonical-amplification}),
\[
       W^*(\widehat T)=\Phi(W^*(T))\cong R.
\]
Finally, every projection in $W^*(\widehat T)'\cap\mathscr M$ commutes with
$\widehat T$ and is therefore $\widehat T$-invariant.  Theorem~\ref{thm:stability}
leaves only $0$ and $I$.  A non-scalar von Neumann algebra contains a
nontrivial projection, so the relative commutant is $\C I$.  This proves
assertion \textup{(iv)} of the Main Theorem.
\end{proof}

\begin{remark}\label{rem:generated-subfactor}
For ambient type $\mathrm{II}_\infty$ or $\mathrm{III}$, the copy of $R$
generated by $\widehat T$ is necessarily a proper irreducible subfactor.
This is the distinction from Chan's generator theorem: our weighted shift
generates an irreducible hyperfinite $\mathrm{II}_1$ subfactor, whereas
Chan's operator generates the whole ambient factor.
\end{remark}

\appendix
\section{The torus model, selected times, angle selection, and the tail estimate}
\label{app:II1-details}

This appendix supplies the details from \cite{OAIInv} needed for
Theorem~\ref{thm:II1-estimates}.
Subsection~\ref{app:selection} proves that the selected times may be
restricted to prescribed multiples.  Subsection~\ref{app:angle-selection}
adds a summable bound on the measures of the stagewise bad sets and selects
one admissible angle
vector.  These are the two parameter refinements of the construction in
\cite{OAIInv}.
Subsection~\ref{app:tail-fields} then verifies that the tail estimate in
\cite{OAIInv} has the form stated in
Theorem~\ref{thm:II1-estimates}\textup{(T)}.  We retain the notation and equation numbers of \cite{OAIInv}, except that its block parameter $m$ is
denoted here by $p$, since $m$ is reserved for characters of $\T^{\N}$.

\subsection{The torus model and the threshold picture}\label{sec:torus-model}

The rotation and the weight have the following explicit form.  The angles
$\theta_i$ and the costs $c_i$ are chosen in \cite{OAIInv}.  Only the
structure displayed here, through Lemma~\ref{lem:crossing}, is used below.

\begin{definition}\label{def:product-threshold-model}
Let $X=\T^\N$ carry normalized Haar measure $\mu$, where we write points of
$\T$ as numbers in $[0,1)$.  Let
\[
   \sigma:X\longrightarrow X,\qquad \sigma(x)=x+\theta,
\]
where $\theta=(\theta_i)_{i\ge1}$.  We assume from
the outset that $0<\theta_i<1$ and
\[
      \sum_i\theta_i<\infty.
\]
For each torus coordinate $i\in\N$, define
\[
      \chi_i:X\longrightarrow\{0,1\},\qquad
      \chi_i(x)=\chi_{[1-\theta_i,1)}(x_i).
\]
Since $\mu\{\chi_i=1\}=\theta_i$ and $\sum_i\theta_i<\infty$, we have
\[
  \mu\Bigl(\bigcup_{i\ge N}\{\chi_i=1\}\Bigr)
      \le \sum_{i\ge N}\theta_i\longrightarrow0.
\]
Hence almost every point $x\in X$ belongs to only finitely many sets
$\{\chi_i=1\}$.  For numbers $c_i\ge0$, define the potential and the weight by
\[
      \varphi:X\longrightarrow[0,\infty],\qquad
      \varphi(x)=\sum_i c_i\chi_i(x),
\]
and
\[
      w:X\longrightarrow[0,1],\qquad w(x)=e^{-\varphi(x)}.
\]
The preceding tail estimate shows that $\varphi(x)<\infty$, and hence
$w(x)>0$, for almost every $x$.  For every integer $k$, define the orbit-sum function
$S_k\varphi:X\to\R$ by
\[
   S_k\varphi=\sum_{r=0}^{k-1}\varphi\circ\sigma^r\quad(k>0),
   \qquad
   S_{-k}\varphi=-S_k\varphi\circ\sigma^{-k}\quad(k>0),
\]
and $S_0\varphi=0$.  Since $F_k=\prod_{r<k}w\circ\sigma^r$ by
Definition~\ref{def:weighted-shift}, and since the number of
$r\in\{0,\ldots,k-1\}$ with $\chi_i(\sigma^rx)=1$ is the number of times
the coordinate orbit $x_i,x_i+\theta_i,\ldots$ passes $0$ in $k$ steps,
namely $\lfloor x_i+k\theta_i\rfloor$, we have
\begin{equation}\label{eq:product-cocycle}
   F_k(x)=e^{-S_k\varphi(x)}
   =\exp\!\left(-\sum_i c_i\lfloor x_i+k\theta_i\rfloor\right).
\end{equation}
This was derived for $k>0$, and both sides equal one for $k=0$.  For $k<0$
it follows from $F_k(x)=F_{-k}(\sigma^kx)^{-1}$, since
$\lfloor\{x_i+k\theta_i\}-k\theta_i\rfloor=-\lfloor x_i+k\theta_i\rfloor$
for $x_i\in[0,1)$.
For a nonzero shift index $k$, the $i$th
\emph{threshold at time $k$} is defined as
\[
   t_i(k)=\{-k\theta_i\},
\]
the point of $\T$ that $k$ steps of the rotation in coordinate $i$ carry to
$0$.
For each fixed $k$, the set on which
$\lfloor x_i+k\theta_i\rfloor\ne0$ has measure at most $|k|\theta_i$ for all
sufficiently large $i$.  The union bound
\[
   \mu\!\left(\bigcup_{i\ge N}\{\lfloor x_i+k\theta_i\rfloor\ne0\}\right)
      \le |k|\sum_{i\ge N}\theta_i
\]
shows that
almost every point $x\in X$ belongs to only finitely many of the sets
$\{x:\lfloor x_i+k\theta_i\rfloor\ne0\}$ indexed by $i$.  Thus the sum in
\eqref{eq:product-cocycle} has only finitely many nonzero terms almost
everywhere.  Taking a countable intersection over $k\in\Z$ and its orbit
translates, we obtain an invariant conull set on which all $F_k$ are defined.
\end{definition}

The additive sums also describe the diagonal intertwiner:
\begin{equation}\label{eq:additive-cocycle}
      \mathcal D_{x,y}e_k
      =e^{-(S_k\varphi(y)-S_k\varphi(x))}e_k.
\end{equation}
Thus two different quantities have to be controlled.  The size of
$S_n\varphi$ determines the norms of the powers and hence quasinilpotence,
whereas the difference $S_k\varphi(y)-S_k\varphi(x)$ determines the
cocycle ratios used to compare two fibers.

Recall from Definition~\ref{def:model-comparison} that $(x,y)\in X\times X$
is ordered when $x_i\le y_i$ for every $i\in\N$.  For such a pair, a
threshold that lies between the two values in a torus coordinate can only
decrease the cocycle ratio.

\begin{lemma}\label{lem:crossing}
For every $k\in\Z$ and every ordered pair of points $(x,y)\in X\times X$
for which $F_k(x)$ and $F_k(y)$ are defined, we have
\[
   \mathsf r_k(x,y):=\frac{F_k(y)}{F_k(x)}
   =\exp\Bigl(-\sum_i c_i\chi_{\{x_i<t_i(k)\le y_i\}}\Bigr)\le1.
\]
Thus every index $i$ for which $x_i<t_i(k)\le y_i$ contributes the
factor $e^{-c_i}$, and the factors from several separating coordinates are
multiplied.  Moreover, $F_k(x)$ is non-increasing in $k$.
\end{lemma}

\begin{proof}
The difference
$\lfloor y_i+k\theta_i\rfloor-\lfloor x_i+k\theta_i\rfloor$ is $1$ if an
integer lies in $(x_i+k\theta_i,\,y_i+k\theta_i]$ and $0$ otherwise, and
since $0\le y_i-x_i<1$ the former happens exactly when
$x_i<\{-k\theta_i\}\le y_i$, that is, when the threshold $t_i(k)$ lies
between $x_i$ and $y_i$.  Summing these
differences in \eqref{eq:product-cocycle}, we get the desired formula.  The
monotonicity follows from $\theta_i>0$.
\end{proof}

We say that the coordinate $i$ \emph{separates} the ordered pair $(x,y)$ at
time $k$ if $x_i<t_i(k)\le y_i$.  In these terms, Lemma~\ref{lem:crossing}
says that each separating coordinate multiplies $F_k(y)/F_k(x)$ by
$e^{-c_i}$.  Figure~\ref{fig:threshold} shows the situation in one
coordinate.

\begin{figure}[H]
\centering
\begin{tikzpicture}[>=Stealth]
  \begin{scope}
    \draw (0,0) circle (1.3);
    \node at (0,-2.2) {time $0$};
    \draw (0,1.3)--(0,1.45); \node[above] at (0,1.45) {$0$};
    \draw[gray,thick] (0,1.3) arc (90:126:1.3);
    \node[gray,font=\scriptsize,anchor=south east] at (-0.55,1.05) {$[1-\theta_i,1)$};
    \draw[very thick] (-90:1.3) arc (-90:-198:1.3);
    \fill (-90:1.3) circle (1.6pt); \node at (-90:1.6) {$x_i$};
    \draw (-144:1.18)--(-144:1.42); \node at (-144:1.85) {$t_i(k)$};
    \fill (-198:1.3) circle (1.6pt); \node at (-198:1.65) {$y_i$};
    \draw[->] (54:1.6) arc (54:0:1.6);
    \node[font=\scriptsize] at (27:1.95) {$+\theta_i$};
  \end{scope}
  \draw[->,thick] (2.2,0)--(3.4,0) node[midway,above,font=\small] {$k$ steps};
  \begin{scope}[xshift=5.8cm]
    \draw (0,0) circle (1.3);
    \node at (0,-2.2) {time $k$};
    \draw (0,1.3)--(0,1.45); \node[above] at (0,1.45) {$0$};
    \draw[gray,thick] (0,1.3) arc (90:126:1.3);
    \draw[very thick] (-216:1.3) arc (-216:-324:1.3);
    \fill (-216:1.3) circle (1.6pt); \node at (-216:1.95) {$x_i+k\theta_i$};
    \fill (36:1.3) circle (1.6pt); \node at (36:1.95) {$y_i+k\theta_i$};
  \end{scope}
\end{tikzpicture}
\caption{A separating coordinate.  Left: the $i$th coordinates of an ordered
pair $(x,y)$ with $x_i<t_i(k)\le y_i$, where $t_i(k)=\{-k\theta_i\}$ is the
point that $k$ rotation steps carry to $0$.  The cost $c_i$ is charged each
time an orbit visits the grey interval $[1-\theta_i,1)$, that is, each time it
is about to pass $0$.  Right: the same two points after $k$ steps.  The arc
from $x_i$ to $y_i$ now contains $0$, so the orbit of $y_i$ has passed $0$
once more than the orbit of $x_i$, and $F_k(y)/F_k(x)$ acquires the factor
$e^{-c_i}$.}
\label{fig:threshold}
\end{figure}

\begin{example}
Let $X=\T^2$ with $\theta=(\theta_1,\theta_2)$, costs $c_1,c_2$, and take
$k>0$.  The threshold $t_i(k)=\{-k\theta_i\}$ is the point of the circle
that is carried to $0$ by $k$ steps of the rotation in coordinate $i$.  A
point $x_i$ with $x_i<t_i(k)$ crosses $0$ exactly $\lfloor k\theta_i\rfloor$
times during the $k$ steps, and a point with $x_i\ge t_i(k)$ crosses one
more time.  If $x_1<t_1(k)\le y_1$ and $x_2,y_2$ lie on the same side of
$t_2(k)$, then the orbit of $y$ pays the cost $c_1$ once more than the orbit
of $x$, and $F_k(y)/F_k(x)=e^{-c_1}$.  The testing measures $\beta_j$ of
Theorem~\ref{thm:II1-estimates} are designed so that, for $|k|$ outside a
finite window, many coordinates separate most pairs, which makes these
ratios small.  At the same time the $L^2$ norms of the two marginal
densities must stay bounded, so that Lemma~\ref{lem:compact-transfer}
applies.
\end{example}

\subsection{Selected times in prescribed multiples}\label{app:selection}

The integer recursion in \cite{OAIInv} chooses, at each stage, a finite set
of positive integers, the selected times.  The whole recursion is
independent of the angles.  Once all integer data are fixed, one angle vector
is chosen from the admissible set of positive measure constructed in
Subsection~\ref{app:angle-selection}.  We need the selected times to be
divisible by a prescribed positive integer $H$, which in our application is
determined by the selected times of the earlier stages and is therefore
independent of all angles.  The selection in \cite{OAIInv} is a greedy
choice subject to a separation condition, and we show that the same greedy
choice can be made among multiples of $H$.

At a stage with block parameter $p$, \cite{OAIInv} puts
\[
      Q=p^{(7/10)p},\qquad \Phi=p^{300},\qquad R=N p^{1000},
\]
where $N=N_j$ is the stage scale of \cite{OAIInv} and $N\le p^2$.
The source requires a selected set of cardinality at least $p^{0.69p}$ and
chooses integers $\mathcal N\subset[Q/2,Q]$
satisfying the separation condition
\begin{equation}\label{eq:source-separation}
 |vn+v'n'|>R
\end{equation}
for distinct $n,n'\in\mathcal N$ and every
$(v,v')\in\Z^2\setminus\{(0,0)\}$ with $|v|,|v'|\le\Phi$.  This is
condition (A.8) of \cite{OAIInv}.

\begin{lemma}
\label{lem:separated-multiples}
Fix $H\ge1$.  For all sufficiently large $p$ there is a set
\[
      \mathcal A\subset H\Z\cap[Q/2,Q]
\]
of cardinality at least $p^{0.69p}$ satisfying
\eqref{eq:source-separation} for every two distinct elements of
$\mathcal A$.
\end{lemma}

\begin{proof}
Let $I_H=H\Z\cap[Q/2,Q]$, so that $|I_H|=Q/(2H)+O(1)$.  Put an edge
between two distinct elements $n,n'\in I_H$ when
\eqref{eq:source-separation} fails for at least one pair $(v,v')$ in the
indicated box.

Fix $n\in I_H$ and a pair with $v'\ne0$.  The inequality
$|vn+v'n'|\le R$ confines $n'$ to an interval of length at most
$2R/|v'|$, which contains at most
\[
       \frac{2R}{|v'|H}+2\le \frac{2R}{H}+2
\]
points of $H\Z$.  There are $O(\Phi^2)$ pairs $(v,v')$.  If $v'=0$ and
$v\ne0$, the inequality is impossible for large $p$ because
$n\ge Q/2>R$.  Thus the graph has maximum degree
$O(\Phi^2(R/H+1))$.  A greedy independent-set argument therefore gives a
separated subset of cardinality at least
\[
   \frac{cQ/H}{\Phi^2(R/H+1)}
      =\frac{cQ}{\Phi^2(R+H)}.
\]
The integer $H$ is already fixed when $p$ is chosen.  Since
$Q=p^{0.7p}$ while $\Phi^2R$ is polynomial in $p$, the last quantity exceeds
$p^{0.69p}$ for all sufficiently large $p$.
\end{proof}

The lemma supplies the deterministic hypotheses used in \cite{OAIInv} to
estimate the phases $\{n\theta_i\}$.  The selected times remain in
$[Q/2,Q]$, and the separation condition (A.8) is unchanged.  The estimates in \cite{OAIInv} for the distribution of one phase and of a pair of phases,
(A.9)--(A.11) there, are proved from those two facts and from the
independent absolutely continuous laws of the block angles.  They do not
require the candidate times to be consecutive integers.  Because all selected sets are fixed before the angle vector is chosen, this
modification does not alter the order of choices.  Consequently the
finite-coordinate measure estimates leading to the orbit-graph approximation of
\cite[Proposition~A.3]{OAIInv}, the construction of the testing measures in
\cite[Lemma~A.7 and Proposition~A.8]{OAIInv}, and the convolution estimates
of Section~A.5 there are unchanged.

\begin{theorem}[Parameter refinements]
\label{thm:construction}
For each $j\ge1$, let $\mathfrak H_j$ be a rule assigning a positive
integer to every history $(\cA_1,\ldots,\cA_{j-1})$.  Then the torus
construction of \cite{OAIInv} may be carried out recursively with
\[
 H_j=\mathfrak H_j(\cA_1,\ldots,\cA_{j-1}),
 \qquad
 \cA_j\subset H_j\Z_{>0}.
\]
The selected sets remain deterministic and are fixed before the angle vector
is chosen.  Moreover, at each stage the same block parameter may be enlarged
to satisfy any additional finite list of lower-bound conditions.  In
particular it may be chosen so that the stagewise bad sets satisfy the
summable bound \eqref{eq:angle-bad-budget} below.  With these refinements, the same
finite-stage estimates as in the source hold with the same reference product
measure.
\end{theorem}

\begin{proof}
At stage $j$, the integer $H_j$ is fixed before the new block parameter is
chosen.  In the recursive construction of \cite[Appendix~A]{OAIInv}, that
parameter is chosen subject to finitely many lower bounds at the current
stage, and \cite[Appendix~A.1]{OAIInv} notes that there is no upper
restriction conflicting with those bounds.  We may therefore choose it
large enough simultaneously for the original stage conditions, for
Lemma~\ref{lem:separated-multiples}, and for the finitely many inequalities
behind the bound \eqref{eq:angle-bad-budget}.  Use the resulting set of multiples in
place of the set $\mathcal N_j$ of \cite{OAIInv}.  The paragraph preceding
the theorem shows that the subsequent estimates are unchanged.  Proceeding
recursively gives the assertion.
\end{proof}

\subsection{Choosing the angle vector by finite-coordinate measure estimates}
\label{app:angle-selection}

Let $\mathbb P$ denote the product of the absolutely continuous angle laws
used in \cite[Appendix~A]{OAIInv}.  It is used only as a reference measure to show that the set of acceptable
parameters has positive measure.
Although $\mathbb P$ is an infinite product measure, each stagewise bad set
depends on only finitely many angle coordinates.  Thus all measure estimates
below are finite-dimensional at each stage.

Fix a master enumeration of the countable sampling requirements used in the
proof of \cite[Proposition~A.3]{OAIInv}: a requirement consists of a finite
set $\mathcal I$, one of the two marginal orientations, and either no cylinder test
or a cylinder rectangle with rational endpoints.  At stage $j$, let
$\mathscr R_j$ be the first $j$ requirements in this enumeration whose
coordinate sets lie in the blocks completed before stage $j$.  This
eligibility condition ensures that the test coordinates in (A.19) already
belong to the finite prefix present at that stage.
Every fixed requirement eventually belongs to every sufficiently late
$\mathscr R_j$.

Enlarge the block parameter $p_j$ if necessary so that, in addition to all
the original lower bounds and the divisibility requirement of
Theorem~\ref{thm:construction}, the following holds.  Let $s_j$ be the
bound, from the proof of \cite[Proposition~A.2]{OAIInv}, on the measure of
the set of angle vectors for which the stage-$j$ phase-range conclusion
fails.  For a requirement $q\in\mathscr R_j$, let
$r_{j,q}$ be the right-hand side of the corresponding instance of
\cite[(A.19)]{OAIInv}, and set
\[
       r_j=\max_{q\in\mathscr R_j} r_{j,q},
\]
with $r_j=0$ if $\mathscr R_j$ is empty.  Each $r_{j,q}$ tends to zero as
$p_j\to\infty$.  Taking the maximum over the finite set avoids any separate
uniformity assumption in $\mathcal I$.  The source constants are uniform in the
coordinate, selected powers, and rational interval endpoints.  Since $p_j$
is subject only to lower bounds, we may require
\begin{equation}\label{eq:angle-bad-budget}
        s_j+|\mathscr R_j|2^{2j}r_j\le 2^{-j-3}.
\end{equation}
For $q\in\mathscr R_j$, Markov's inequality applied to the squared
$L^2$ error in (A.19) shows that the set on which the $L^2$ error itself exceeds
$2^{-j}$ has $\mathbb P$-measure at most $2^{2j}r_{j,q}\le2^{2j}r_j$.
The union bound, together with \eqref{eq:angle-bad-budget}, therefore gives
a stage-$j$ bad set of measure at most $2^{-j-3}$.  Hence the union of the
bad sets over all stages has measure strictly less than one.

Remove also the countable union of rational-dependence hyperplanes
\[
  \{\theta: q_0+q_1\theta_1+\cdots+q_d\theta_d=0\},
  \qquad (q_0,\ldots,q_d)\in\mathbb Z^{d+1}\setminus\{0\},
\]
which has $\mathbb P$-measure zero.  The remaining set, denoted
$\Theta_{\rm good}$, has positive $\mathbb P$-measure.

Fix $\theta\in\Theta_{\rm good}$.  The phase-range conclusions of
\cite[Proposition~A.2]{OAIInv} hold at every sufficiently large stage.  Every fixed sampling requirement belongs to $\mathscr R_j$ for all
sufficiently large $j$.  At those stages its $L^2$ error is at most
$2^{-j}$, so this error tends to zero.  The remainder of the
proof of \cite[Proposition~A.3]{OAIInv} is deterministic: the no-test case
gives uniform $L^2$ bounds on the two marginals, the rational cylinder tests
give convergence on a convergence-determining class, and the tail trimming
preserves the marginal bounds.  Thus the ordered orbit-pair measures
converge to $\lambda_{\mathcal I}$ for every finite $\mathcal I$.  This proves property
\textup{(O)} for every $\theta\in\Theta_{\rm good}$.

No additional exceptional set in the angle parameter is needed for
\textup{(C)} or \textup{(T)}.  Once the angle vector is fixed, \cite[Lemma~A.7 and
Proposition~A.8]{OAIInv} construct the endpoint couplings and transfer the
column identity deterministically.  Likewise \cite[(A.46)--(A.55)]{OAIInv}
are estimates under those endpoint couplings, and their only use of the angle
vector is through the phase-range conclusions of Proposition~A.2, namely
at (A.50)--(A.52).  Hence the bad sets removed above already account for every
angle-dependent input to \textup{(C)} and \textup{(T)}.

The measure $\mathbb P$ is therefore used only to prove that
$\Theta_{\rm good}$ is nonempty.  No angle vector is sampled, and no
Borel--Cantelli argument is needed.  A stage-by-stage or explicit choice of
the angles would require a new proof of the growing-dimensional sampling
estimate (A.17), whose proof in \cite{OAIInv} uses independence across the
angle coordinates.

\subsection{The tail estimate for unit-ball vector fields}\label{app:tail-fields}

The infinite-tail estimate can be written directly on the endpoint
coupling.  Fix $j$ and write $\beta_j$ for the testing measure of
\textup{(C)}.  Let
\[
   \beta_j(dx,dy)=\beta_j^{(1)}(dx)\,\kappa_x(dy)
                 =\beta_j^{(2)}(dy)\,\kappa'_y(dx)
\]
be disintegrations over the two endpoints.  The exceptional sets
$H_k^{(1)},H_k^{(2)}$ of \cite[(A.53)--(A.55)]{OAIInv} are endpoint
measurable.  Since $\beta_j$ is the endpoint push-forward of the coupling
used there, those estimates say, for every sufficiently large $j$ and every
relevant $k$,
\begin{equation}\label{eq:kernel-exceptional}
   \kappa_x(H_k^{(1)}(x,\cdot))\le\varpi_j,
   \qquad
   \kappa'_y(H_k^{(2)}(\cdot,y))\le\varpi_j,
   \qquad
   \varpi_j=e^{-L_j/400},
\end{equation}
for almost every endpoint.  The same source estimates give, on the good
endpoint set $G_j$ and for every $|k|>K_j$,
\begin{equation}\label{eq:ratio-exceptional-split}
   \mathsf r_k(x,y)\le \vartheta_j
       +\mathbf1_{H_k^{(1)}}(x,y)
       +\mathbf1_{H_k^{(2)}}(x,y),
   \qquad \vartheta_j=e^{-L_j}.
\end{equation}
The finite-window bounds and the positive lower bound for
$\beta_j(G_j)$ are the endpoint consequences of
\cite[(A.46)--(A.50)]{OAIInv}.

Let $u,v:X\to\ell^2(\mathbb Z)$ be measurable unit-ball fields and let
$0\le n\le2K_j$.  For an omitted index $r$, choose
\[
   k(r)=\begin{cases}
          r,& |r|>K_j,\\
          n+r,& |r|\le K_j,
        \end{cases}
\]
so that $|k(r)|>K_j$.  Orderedness and the cocycle identity give
\[
 |A_rB_{-n-r}|
   =|u_r(x)|\,|v_{n+r}(y)|
      \frac{F_{n+r}(y)}{F_r(x)}
   \le |u_r(x)|\,|v_{n+r}(y)|\mathsf r_{k(r)}(x,y).
\]
The contribution of the constant term $\vartheta_j$ in
\eqref{eq:ratio-exceptional-split} is at most $\vartheta_j$ by
Cauchy--Schwarz.  For the first exceptional family, another
Cauchy--Schwarz inequality gives pointwise
\[
 \sum_r |u_r(x)|\,|v_{n+r}(y)|
       \mathbf1_{H_{k(r)}^{(1)}}
 \le
 \left(\sum_r |u_r(x)|^2
       \mathbf1_{H_{k(r)}^{(1)}}\right)^{1/2}.
\]
After integration, Jensen's inequality and the first disintegration in
\eqref{eq:kernel-exceptional} show that this term is at most
$\varpi_j^{1/2}$.  Indeed,
\[
 \int\sum_r|u_r(x)|^2
          \mathbf1_{H_{k(r)}^{(1)}}\,d\beta_j
 \le \varpi_j
       \int\sum_r|u_r(x)|^2\,d\beta_j^{(1)}(x)
 \le \varpi_j.
\]
Using the second disintegration puts the exceptional indicator with the
$v$-square and gives the same bound for $H_{k(r)}^{(2)}$.  Consequently,
for each $n$,
\[
   \int_{\Omega_j(u,v)}|\mathcal T_{j,n}|\,d\beta_j
       \le \vartheta_j+2\varpi_j^{1/2}
       =e^{-L_j}+2e^{-L_j/800}.
\]
Summing over $0\le n\le2K_j$ gives the infinite-tail estimate used in
\textup{(T)}.  This is the Cauchy--Schwarz estimate of
\cite[Lemma~5.1]{OAIInv}, written directly for the endpoint coupling.

Our Lemma~\ref{lem:finite-convolution} reproduces
\cite[Lemma~2.2]{OAIInv} with the same window $[-K_j,K_j]$, the same
maximum over $0\le n\le2K_j$, and the same coefficient bound $D_j$.  The
order of numerical choices in Appendix~A.1 of \cite{OAIInv} gives
$\varepsilon_j=\varepsilon(K_j,D_j,1/j)$ before $L_j$ is chosen, and
(A.56) yields
\[
 (2K_j+1)\bigl(e^{-L_j}+2e^{-L_j/800}\bigr)
       \le \frac{\eps(K_j,D_j,1/j)}{j}.
\]
Thus the normalized tail estimate in \textup{(T)} is at most $1/j$ from a
stage depending only on the fixed torus data.

Finally, the $L^2$ bounds on the two marginals of $\beta_j$ show that the
sets $\{|u_0|<1/j\}$ and $\{|v_0|<1/j\}$ remove $o(1)$ of the mass
whenever $u_0$ and $v_0$ are nonzero almost everywhere.  The endpoint
good set satisfies $\beta_j(G_j)\ge c_1$ for all sufficiently large $j$, with
$c_1>0$ independent of the fields.  Taking $c_0=c_1/2$, we obtain
$\beta_j(\Omega_j(u,v))\ge c_0$ for all sufficiently large $j$.  This
proves \textup{(T)} in the form stated in
Theorem~\ref{thm:II1-estimates}.

\subsection{Verification of Theorem~\ref{thm:II1-estimates}}
\label{app:verify-II1-estimates}

\begin{proof}[Proof of Theorem~\ref{thm:II1-estimates}]
Appendix~A.1 of \cite{OAIInv} fixes the
integer scales and numerical parameters before the angle variables enter.
In particular, its cutoff is $1/j$ and
\[
       \varepsilon_j=\varepsilon(K_j,D_j,1/j),
\]
and $L_j$ is then chosen, after $K_j,D_j$ and $\varepsilon_j$ are fixed, so
that the normalized tail estimate is at most $1/j$.

Appendix~\ref{app:angle-selection}
uses the explicit estimates in Appendix~A.2 of \cite{OAIInv} as finite-coordinate measure
bounds.  The block parameters are enlarged so that the total measure of all
stagewise bad sets is strictly less than one.  Hence the complement contains
a positive-measure set $\Theta_{\rm good}$, and every angle vector in that
set satisfies rational independence, the phase-range estimates, and all the
orbit-pair sampling conclusions required below.

Without the two parameter refinements, \textup{(Q)} is
\cite[Theorem~A.1]{OAIInv}.  Strict positivity of the costs follows already
from \cite[(A.2)--(A.5) and the conclusion of Appendix~A]{OAIInv}, where
$L_j\ge1$, $C_j=\max\{L_j,K_j^2\}$, and $c_i=C_j$ on the block $J_j$.
Property \textup{(O)} is the deterministic consequence
of \cite[Proposition~A.3]{OAIInv} recorded in
Appendix~\ref{app:angle-selection}.  Property \textup{(C)} is the endpoint
coupling of \cite[Proposition~A.8]{OAIInv}, constructed using
\cite[Lemma~A.7]{OAIInv}, and its marginal bounds are those proved there.

For \textup{(T)}, the cutoff and finite-window estimates are those of
\cite[(A.49)]{OAIInv}.  The large-index exceptional sets satisfy the
one-sided conditional bounds (A.53) and (A.55).  Appendix~\ref{app:tail-fields}
rewrites the resulting infinite-tail estimate directly on the endpoint
coupling by disintegration and Cauchy--Schwarz, so no labeled probability
space is needed.  The source inequality (A.56) gives
\[
 (2K_j+1)\bigl(e^{-L_j}+2e^{-L_j/800}\bigr)
       \le \frac{\varepsilon(K_j,D_j,1/j)}{j}.
\]
The phase-range estimates are part of the fixed definition of
$\Theta_{\rm good}$, so the cutoff in \textup{(T)} depends only on the
chosen torus data and is uniform in the vector fields.

At stage $j$, the
rule $\mathfrak H_j$ makes $H_j$ a deterministic function of the already
selected sets.  Theorem~\ref{thm:construction} repeats the selection of
times from \cite{OAIInv} inside $H_j\Z\cap[Q_j/2,Q_j]$ and then enlarges
the same block parameter, if necessary, to meet the summable bound \eqref{eq:angle-bad-budget}.  The source permits such
enlargement because all relevant stage conditions are lower bounds, and the
selected-time estimates depend only on range and separation.  This proves
\textup{(Q)}--\textup{(T)} and the asserted order of choices.
\end{proof}

\section{Weak limits of column identities}\label{app:weak-limits}

This appendix contains the proof of Lemma~\ref{lem:compact-transfer},
which is used twice in the stability argument.

\begin{proof}[Proof of Lemma~\ref{lem:compact-transfer}]
Weak convergence of $\beta_j$ implies weak convergence of each marginal.
Fix $r\in\{1,2\}$.  For every $f\in C(Y)$,
\[
  \left|\int_Y f\,d\beta^{(r)}\right|
   =\lim_j\left|\int_Y f g_j^{(r)}\,d\mathfrak m\right|
   \le C_r\|f\|_{L^2(\mathfrak m)}.
\]
Since $C(Y)$ is dense in $L^2(\mathfrak m)$, this functional extends to
$L^2(\mathfrak m)$.  By the Riesz representation theorem there is
$g^{(r)}\in L^2(\mathfrak m)$ with
$\|g^{(r)}\|_2\le C_r$ and
$d\beta^{(r)}=g^{(r)}d\mathfrak m$.  In particular, for every measurable
$A\subseteq Y$,
\[
   \sup_j\beta_j^{(r)}(A)\le C_r\mathfrak m(A)^{1/2},
   \qquad
   \beta^{(r)}(A)\le C_r\mathfrak m(A)^{1/2}.
\]

Fix $a\in\Z$.  Let $\Psi_a$ denote the left-hand side of
\eqref{eq:comparison-coefficients-product}, and let $\Psi_a^{(N)}$ be the
sum restricted to $|k|\le N$.  On $X$-ordered pairs the cocycle ratios are
at most one, and the $a$th row of $I-E_{y'}$ has norm at most one.  Hence
\[
   |\Psi_a-\Psi_a^{(N)}|\le t_N(y),\qquad
   t_N(y)=\Bigl(\sum_{|k|>N}|e_{k0}(y)|^2\Bigr)^{1/2}.
\]
The functions $t_N$ are bounded by one and decrease to zero almost
everywhere, so $\|t_N\|_{L^2(\mathfrak m)}\to0$.  Therefore
\[
   \sup_j\int t_N(y)\,d\beta_j(y,y')
      \le C_1\|t_N\|_2\longrightarrow0,
   \qquad
   \int t_N(y)\,d\beta(y,y')\longrightarrow0.
\]

Fix $N$.  All functions appearing in $\Psi_a^{(N)}$ are finite almost
everywhere.  For negative $k$ the functions $\widetilde F_k$ need not be
bounded, but this causes no difficulty for Lusin's theorem.  Choose a
compact set $C\subseteq Y$ such that $\mathfrak m(Y\setminus C)$ is
arbitrarily small and every one of these finitely many functions is
continuous on $C$.  On $C\times C$ the truncated expression is continuous.
Let
\[
   \operatorname{rad}(z)=\frac{z}{\max\{1,|z|\}},\qquad z\in\C,
\]
and put $J_N=\operatorname{rad}\circ\Psi_a^{(N)}$ on $C\times C$.
On an $X$-ordered pair the cocycle ratios are at most one and the relevant
row and column vectors have norm at most one, so
$|\Psi_a^{(N)}|\le1$.  Hence $J_N=\Psi_a^{(N)}$ on the $X$-ordered part of
$C\times C$.  By the Tietze extension theorem, applied to the real and
imaginary parts, $J_N$ has a continuous extension
$\Gamma_N:Y\times Y\to\C$ with $|\Gamma_N|\le\sqrt2$.

Put $R_C=(C\times C)^c$.  The marginal estimates above give
\[
  \sup_j\beta_j(R_C)+\beta(R_C)
   \le 2(C_1+C_2)\mathfrak m(Y\setminus C)^{1/2}.
\]
Since every $\beta_j$ is concentrated on $X$-ordered pairs and
$\Psi_a=0$ $\beta_j$-almost everywhere, on the $X$-ordered part of
$C\times C$, $\beta_j$-almost everywhere, we have
\[
   |\Gamma_N|=|\Psi_a^{(N)}|
      \le |\Psi_a-\Psi_a^{(N)}|
      \le t_N(y).
\]
Consequently
\[
   \int |\Gamma_N|\,d\beta_j
      \le \int t_N(y)\,d\beta_j(y,y')
          +\sqrt2\,\beta_j(R_C).
\]
The function $|\Gamma_N|$ is continuous and bounded, so weak convergence gives
\[
   \int |\Gamma_N|\,d\beta
      \le \limsup_j\int t_N(y)\,d\beta_j(y,y')
          +\sqrt2\,\limsup_j\beta_j(R_C).
\]
On the $X$-ordered part of $C\times C$ we also have
$\Gamma_N=\Psi_a^{(N)}$.  Therefore
\[
 \int |\Psi_a|\,d\beta
 \le \int t_N(y)\,d\beta
    + \int |\Gamma_N|\,d\beta
    + \beta(R_C).
\]
Here $|\Psi_a|\le1$ on ordered pairs by Cauchy--Schwarz.  First let
$\mathfrak m(Y\setminus C)\to0$, and then let $N\to\infty$.  We obtain
\[
      \int|\Psi_a|\,d\beta=0.
\]
Since $a\in\Z$ was arbitrary, the column identity holds $\beta$-almost
everywhere.
\end{proof}

\section*{Provenance and AI assistance}

The quantitative $\mathrm{II}_1$ input comes from Appendix~A of \cite{OAIInv},
summarized in Theorem~\ref{thm:II1-estimates}.  Appendix~\ref{app:II1-details}
verifies the two parameter refinements used here (prescribed divisibility
of the selected times and a summable bound on the measures of the stagewise
bad sets) and rewrites
the tail estimate directly on the endpoint coupling.  The contributions of the present paper are the stability theorem, the
binary-odometer realization of the remaining hyperfinite factor types, and
Proposition~\ref{prop:base-generates}, which identifies the algebra generated
by the base weighted shift.

ChatGPT and Claude were used in developing, checking, and editing the
manuscript.  Responsibility for the mathematical claims and citations rests
with the author.

\end{document}